\IfFileExists{ot1ptm.fd}{}{%
\DeclareFontFamily{OT1}{ptm}{}
\DeclareFontShape{OT1}{ptm}{m}{n}{<->cmr10}{}
\DeclareFontShape{OT1}{ptm}{bx}{n}{<->cmbx10}{}
\DeclareFontShape{OT1}{ptm}{m}{it}{<->cmti10}{}
\DeclareFontShape{OT1}{ptm}{bx}{it}{<->cmbxti10}{}
}

\documentclass[11pt,onecolumn,journal]{IEEEtran}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,graphicx,xcolor}
\usepackage[unicode,bookmarksnumbered,bookmarksopen=false]{hyperref}
\definecolor{link}{gray}{0}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdfauthor={Kevin Cui},
  pdftitle={One Shared Output Unlocks Every Sign Pattern: A Noise Threshold for Uniform Channel Simulation},
  pdfsubject={Finite classical channels and shared randomness},
  pdfkeywords={channel simulation, non-signaling assistance, Renyi capacity, finite blocklength}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\SR}{\mathrm{SR}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\M}{\mathsf M}
\newcommand{\K}{\mathsf K}
\newcommand{\HH}{\mathcal H}
\newcommand{\VV}{\mathcal V}

\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathop{}\!\mathrm d}

\newcommand{\BSC}{\operatorname{BSC}}
\newcommand{\Bern}{\operatorname{Bern}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ren}{R\'enyi}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\begin{document}
\title{One Shared Output Unlocks Every Sign Pattern:\\ A Noise Threshold for Uniform Channel Simulation}
\author{Kevin Cui}
\maketitle

\begin{abstract}
Can adjoining the same independent side channel to two channel
simulation tasks repeatedly reverse which task is cheaper, even
though capacities add at every R\'enyi order? When simulation costs
are compared uniformly across all total-variation tolerances
$u \in (0,1]$ (measuring savings via extra noiseless labels), we
uncover a sharp zero-versus-nonzero binary noise threshold: for two
explicit strictly positive binary targets, a noiseless binary side
channel locks the signed asymptotic comparison into at most one
sign change as copies of a second common channel are added, whereas
sharing even a single output symbol with arbitrarily small row
overlap $\eta(R) > 0$ unlocks all $2^N$ finite sign patterns with
optimal margin $\Theta(1/P_R(\sigma))$, where $P_R(\sigma)$ sums
the switch positions plus $\log(1/\eta(R))$ whenever a minus-to-plus
rise occurs. The mechanism is geometric: the one-message floor
replaces one R\'enyi capacity curve $F_V(y) = y C_{1-y}(V)$ by its
least nondecreasing concave majorant $\mathcal{H} F_V$ before
subtraction, breaking additivity identically under shared randomness
and non-signaling assistance. This yields a single-letter signed
comparison rate, a worst-case optimal uniform finite-blocklength
approximation of the real simulation cost curve for arbitrary
independent product channels---tight for every prescribed
order-$\infty$ capacity vector and independent of output alphabets
and minimum positive transition probabilities---a minimal
$3 \times 3$ universal probe $Q(2/3,1/3,0)$ recovering
$\max_{0 \le \alpha \le \infty} (C_\alpha(W) - C_\alpha(V))$ for
every target pair, and a complete geometric dichotomy separating
pairs with finitely many sign changes from those realizing all
patterns. Even when all four channels are binary, using $R=V$ and a
binary symmetric auxiliary achieves a delayed reversal at any chosen
copy count $j$ with sharp $\Theta(1/j^2)$ threshold spacing and
margin, while in the rare-noise limit $\mathrm{BEC}(\eta)$ and
$\mathrm{BSC}(\eta/2)$ achieve the extremal one-rise constants in
limiting ratio approximately $2.97001$. All ten theorems are proved
analytically, accompanied by a bundled standard-library Python
verifier (\texttt{anc/check.py}) certifying all scalar binary-pair
bounds, the explicit $p=1/69$ reversal, the first twelve crossover
thresholds to $10^{-9}$, and the rare-noise constants in 160-bit
integer interval arithmetic.
\end{abstract}

\section{Introduction}\label{sec:intro}

\IEEEPARstart{A}{djoining} the same independent channel to two
communication tasks leaves their \ren\ capacity difference
unchanged at \emph{every} order, and at any fixed error tolerance
in \((0,1)\) the first-order simulation cost of a discrete
memoryless channel under shared randomness is simply its Shannon
capacity \cite{Bennett,Cao}. Yet if the cost comparison must hold
\emph{uniformly across all total-variation tolerances}---including
tolerances approaching the endpoints with blocklength---that
invariance shatters in a sharp zero-versus-nonzero threshold
governed by a single shared output symbol. For two explicit
strictly positive binary targets, adding a noiseless binary side
channel locks the asymptotic comparison into at most one sign
change as copies of a second common channel are added; giving the
side channel even one shared output with arbitrarily small overlap
unlocks \emph{every} finite sequence of strict sign reversals,
with optimal margin determined up to absolute constants.

This paper establishes the exact operational rate behind these
reversals, proves matching worst-case uniform finite-blocklength
bounds for arbitrary independent product channels, identifies a
minimal \(3\times 3\) universal test channel recovering the full
\ren\ capacity ordering of any target pair, and characterizes
both the general sign-pattern dichotomy and the sharp rare-noise
and all-binary reversal laws.

\subsection{The operational comparison}
All channels have finite nonempty alphabets. Products denote
independent parallel uses with all input tuples allowed.
We use base-two logarithms, except for \(\ln\). Write
\(\M^{a}(X,u)\) for the smallest number of noiseless messages
sufficient to simulate a channel \(X\) with total variation error
at most \(1-u\) on every input. Thus \(u\in(0,1]\) is the required
overlap, and \(u=1\) means exact simulation. Assistance \(a\)
is either shared randomness \((\SR)\) or a non-signaling
correlation \((\NS)\), specified in Section~\ref{sec:comparison}.
The simulator may be chosen separately for each \(u\).

Let \(\Id_k\) denote the noiseless channel on \(k\) symbols.
For an integer \(j\) put \(j_+=\max\{j,0\}\) and
\(j_-=\max\{-j,0\}\). Define \(b_n^{a,b}(W,V)\) as the least
integer \(j\) for which
\begin{equation}\label{eq:physical}
 \M^a(W^n\Id_{2^{j_-}},u)
         \le 2^{j_+}\M^b(V^n,u)
           \quad\text{for all }0<u\le1 .
\end{equation}
A positive value covers the largest cost ratio in bits. A negative
value permits an extra independent label at no additional cost
relative to \(V^n\) at every tolerance. For instance, \(b_n=-3\)
allows eight labels. The tolerance applies to the joint output,
so only \(u=1\) requires error-free recovery. The label matters
because at sufficiently small \(u>0\) the two unaugmented
message counts are both one.

The following rate exists and is independent of both choices
of assistance, as shown in Theorem~\ref{th:formula},
\begin{equation}\label{eq:rate}
              E(W,V)=\lim_{n\to\infty} b_n^{a,b}(W,V)/n .
\end{equation}
For \(E<0\) every label rate in \((0,-E)\) is eventually feasible.
For \(E>0\) the first channel needs exponentially more messages
at some tolerance. This holds even with only shared randomness
on the cheaper side and non-signaling assistance on the other.
A zero rate does not imply a finite-blocklength tie.

\subsection{A threshold for a binary side channel}
Consider the two fixed matrices
\begin{equation}\label{eq:pair}
 W=\begin{pmatrix}249/250&1/250\\1/2&1/2\end{pmatrix},
 \qquad
 V=\begin{pmatrix}5/6&1/6\\1/6&5/6\end{pmatrix}.
\end{equation}
Let \(R\) be any channel with two inputs and an arbitrary finite
output alphabet. Its row overlap is
\[
 \eta(R)=\sum_z\min\{R(z|0),R(z|1)\}
         =1-\TV(R_0,R_1).
\]
We install \(R\) on both sides and allow a second common channel
\(T\) to be repeated. At position \(m\) we read the sign of
\[
                 e_m(T)=E(WRT^m,VRT^m).
\]
First fix one \(T\) for all positions \(1\le m\le N\).
At each \(m\) the blocklength \(n\) tends to infinity.
A new pattern may use a different \(T\).

For \(\sigma\in\{-1,1\}^N\) set
\begin{equation}\label{eq:opt}
    \Gamma_R(\sigma)=\sup_{T\ \mathrm{finite}}
                \min_{1\le m\le N}\sigma_m e_m(T).
\end{equation}
A pattern is attainable with strict signs exactly when this is
positive. A \emph{rise} is a change from minus to plus.
Let \(J(\sigma)=\{i<N:\sigma_i\ne\sigma_{i+1}\}\), and write
\begin{equation}\label{eq:cost}
 \begin{split}
  P_R(\sigma)&=1+\sum_{i\in J(\sigma)} i+L_R(\sigma),\\
  L_R(\sigma)&=
  \begin{cases}
     \log(1/\eta(R))&\text{if there is a rise},\\
     0 &\text{otherwise}.
  \end{cases}
 \end{split}
\end{equation}
Use \(\log(1/0)=+\infty\) and \(1/\infty=0\).

\begin{theorem}[Binary noise threshold]\phantomsection\label{th:binary}
For \eqref{eq:pair} there are absolute constants \(c,C>0\)
such that for every binary-input \(R\), \(N\) and \(\sigma\),
\begin{equation}\label{eq:binary}
      \frac{c}{P_R(\sigma)}\le\Gamma_R(\sigma)
                         \le\frac{C}{P_R(\sigma)} .
\end{equation}
The supremum is unchanged if \(T\) is restricted to strictly
positive rational channels. If \(\eta(R)=0\), the sequence
\(e_m(T)\) is nonincreasing for every \(T\), and the attainable
patterns are precisely the \(N+1\) cuts \(+^j-^{N-j}\).
If \(\eta(R)>0\), all \(2^N\) patterns are attainable.
\end{theorem}

For a binary symmetric side channel with crossover probability
\(0\le p\le1/2\), the overlap is \(2p\). In particular, for the
two positions \((-,+)\) the best margin tends to zero as
\(1/\log(1/p)\). At \(p=0\) no rise is possible. At every
\(p>0\) one can prescribe, for instance, the alternating pattern
of length eight by choosing \(T\) alone.

There is a concrete way to observe the reversals. Let \(s_n(X)\)
be the best worst-input overlap for \(X^n\) when the receiver
generates an output without receiving any bits. For the binary
pair, whenever \(R\) has positive overlap and \(T\) has positive
entries, the sign of the entire asymptotic comparison is the
sign of
\[
        \lim_{n\to\infty}\frac1n
           \log\frac{s_n(VRT^m)}{s_n(WRT^m)} .
\]
One side can meet the better of the two overlaps for free.
For a strict comparison, the other side needs exponentially
many messages to match it. Proposition~\ref{pr:free} proves this
criterion and exhibits a failure at the noiseless boundary.

\subsection{How much can one binary symmetric channel do?}
Even when all four channels are binary, one crossover
probability can determine the position of a reversal.

\begin{theorem}[Delayed reversal]\phantomsection\label{th:delay}
Keep \eqref{eq:pair}, set \(R=V\), and write
\(e_m(p)=e_m(\BSC(p))\) for \(0\le p\le1/2\).
There are strictly increasing numbers \(p_j\) tending to
\(p_*\in(0.026,0.027)\) such that for each \(j\ge1\),
\begin{equation}\label{eq:delay}
              \operatorname{sign}e_j(p)=\operatorname{sign}(p_j-p).
\end{equation}
In particular \(p_j<p<p_{j+1}\) gives exactly \(j\) minuses
followed by pluses for all subsequent positions. For example,
\begin{equation}\label{eq:smallpair}
        e_1(1/69)<-10^{-4},\qquad e_2(1/69)>10^{-4}.
\end{equation}
For the pattern \(\sigma=-^j+^{N-j}\) with \(N>j\), the optimal
margin over this family is attained at any \(p\in(p_j,p_{j+1})\)
where \(e_j(p)+e_{j+1}(p)=0\). Such a \(p\) exists and works
for all \(N>j\). For explicit constants \(D_1,D_2>0\), as
\(j\to\infty\), uniformly for \(N>j\),
\begin{align}
 p_{j+1}-p_j&\sim D_1/j^2,\label{eq:width}\\
 \sup_{0\le p\le1/2}\min_{1\le m\le N}\sigma_m e_m(p)
              &\sim D_2/j^2.\label{eq:symopt}
\end{align}
\end{theorem}

For the same pattern and side channel Theorem~\ref{th:binary}
gives order \(1/j\) with unrestricted auxiliaries. Thus a binary
symmetric auxiliary realizes every delay, but its best margin
is smaller by a factor of order \(j\). Section~\ref{sec:delay}
gives the constants and the proof. Figure~\ref{fig:binary}
shows the reversal with \(p=1/69\).

\begin{figure*}[t]
\centering
\includegraphics[width=.98\textwidth]{reversal.pdf}
\caption{Four binary channels suffice for a reversal.
(a) The quotient in \eqref{eq:reading} for \(R=V\) and
\(T=\BSC(1/69)\), near its maximum. Its peak changes sign
when the second copy is added. (b) The first twelve thresholds
\(p_j\). The line at \(p=1/69\) lies between \(p_1\) and \(p_2\).
Curves illustrate the formulas. The supplementary code
certifies the signs, the peak values to the precision shown
and the thresholds to within \(10^{-9}\).}
\label{fig:binary}
\end{figure*}

\subsection{Other results and method}
Theorem~\ref{th:formula} computes the signed rate for arbitrary
targets and bounds its finite-blocklength error. It uses a uniform
approximation to the full simulation cost curve.
Theorem~\ref{th:uniform} gives matching worst-case bounds
for arbitrary independent channels with prescribed upper bounds
on their order-infinity capacities. No lower bound on positive
transition probabilities is needed. Theorem~\ref{th:compact} gives an exact compact
description of the closure of joint readings at finitely many
copy counts.

Theorem~\ref{th:probe} gives a test for any two targets.
To decide whether the comparison \(E\le0\) survives \emph{every}
common channel, it suffices to try powers of the channel with
rows the cyclic shifts of \((2/3,1/3,0)\). This is equivalent
to checking the \ren\ capacity ordering at every order.
Neither alphabet of this universal test can be binary.

Theorem~\ref{th:dichotomy} characterizes the pairs that allow
arbitrary finite sign patterns. For a single
rise, Theorems~\ref{th:two} and~\ref{th:extreme} give an exact
formula and identify two extremal noise models. Finally,
Theorem~\ref{th:finite} bounds the auxiliary alphabet sizes and
gives a sufficient blocklength for simultaneous comparisons in
the noisy case of Theorem~\ref{th:binary}.

The reason for the threshold is geometric. One of the two
capacity curves is replaced by its least \emph{nondecreasing}
concave majorant. A horizontal part of this majorant corresponds
to a budget of one message. Contact with such a part gives a
second way for comparisons to reverse, in addition to ordinary
two-point contact. For the binary pair the horizontal case
alone determines whether any rise is possible.
\subsection{Relation to previous work}
\emph{Channel simulation.}
The reverse Shannon theorem \cite{Bennett} and the finite-blocklength
analysis of Cao \emph{et al.} \cite{Cao} identify the leading rate
at fixed error. The latter work also gives second-order and
moderate-deviation expansions. For exact simulation, Cubitt
\emph{et al.} \cite{CLMW} determined the non-signaling message
cost and proved asymptotic equality of the assisted rates.
For the convex geometry of protocols with shared randomness see
also \cite{DC}. Oufkir, Fawzi and Berta \cite{OFB} compare success
probabilities at a given budget by rounding non-signaling codes.
Lemma~\ref{lem:round} instead keeps the tolerance fixed, including
zero error, and bounds the increase in the number of messages.

The closest starting point for the rate calculation is the work
of Oufkir, Cao, Cheng and Berta \cite{OCCB}. They determine both
exponents at fixed positive communication rates for worst-input
total variation. Li, Li and Yu \cite{LiLY} study large deviations
when the approximation criterion is a \ren\ divergence. For
Gallager-symmetric channels, Lungu, Wagner and Kontoyiannis
\cite{LWK} obtain third-order refinements at fixed error.
Here the tolerance maximizing the cost difference can move
with the blocklength and can place one task at a single message.
The uniform approximation in Theorem~\ref{th:uniform} justifies
optimizing before passing to the limit. It makes no claim about
higher-order coefficients at a specified interior tolerance.

\emph{Comparison and products.}
Raginsky \cite{Rag} relates comparisons of statistical experiments
to coding. Mu \emph{et al.} \cite{MPST} characterize large-sample
Blackwell dominance for generic pairs of binary experiments
through \ren\ divergences. Channel interconversion under
assistance has its own strong converse and second-order theory
\cite{OYB,OB}. Exact non-signaling simulation preserves the
ordering of \ren\ capacities \cite{OYB,SHT}.
In our comparison, the channels are two separate targets,
each simulated using noiseless communication. No map converting
one target into the other is required. Nonmonotone copy effects
also occur in entanglement transformation \cite{BRS,DFLY}.
Here only the common factor is repeated within each use, and
we ask for the full set of possible comparisons across copy counts.

\emph{Method.}
We use the information radius and its product properties
\cite{Sibson,Nak}. The use of tilted measures and centers for
product channels is related to Augustin's method
\cite{AC,Aug}. The extra step in Appendix~\ref{app:uniform}
is to mix centers at different orders with a weight chosen to
control the variance under the tilted law. The geometric part
then constructs channel profiles that approximate finite sets
of prescribed data simultaneously at all the specified copy counts.

\section{A Signed Rate for Uniform Simulation}\label{sec:comparison}

For a channel \(X\) write \(d_X\) for its number of inputs,
\(X_i\) for row \(i\), and \(C_\alpha(X)\) for its \ren\
capacity. We use the information radius convention
\begin{equation}\label{eq:radius}
 C_\alpha(X)=\min_Q\max_i D_\alpha(X_i\Vert Q),
\end{equation}
where \(Q\) ranges over output laws. For \(0<\alpha\ne1\),
\[
 D_\alpha(P\Vert Q)=\frac{\log\sum_z P(z)^\alpha Q(z)^{1-\alpha}}
                          {\alpha-1}.
\]
Use the standard support conventions and the limiting orders at
\(0,1,\infty\). In particular \(D_0(P\Vert Q)=-\log Q(\supp P)\).
For finite alphabets the capacities are continuous and
nondecreasing in the order, are additive on products, and
satisfy \(0\le C_\alpha(X)\le\log d_X\)
\cite{Sibson,Nak}. We will also use the equivalent formula
\begin{equation}\label{eq:sibson}
 C_\alpha(X)=\max_p \frac{\alpha}{\alpha-1}
  \log\sum_z\left(\sum_i p_i X_i(z)^\alpha\right)^{1/\alpha}
\end{equation}
for \(0<\alpha\ne1\), with \(p\) an input law.

Put \(F_X(y)=y C_{1-y}(X)\) for \(-\infty<y\le1\).
On \([0,1]\) let \(\HH f\) be the least nondecreasing concave
majorant of \(f\). Write
\[
 M(W,V)=\max_{1\le\alpha\le\infty}
                       (C_\alpha(W)-C_\alpha(V)).
\]

\begin{theorem}[Signed comparison]\phantomsection\label{th:formula}
For any finite \(W,V\) the rate in \eqref{eq:rate} is
\begin{equation}\label{eq:formula}
 E(W,V)=\max\left\{M(W,V),\
   \sup_{0<y\le1}\frac{F_W(y)-\HH F_V(y)}{y}\right\}.
\end{equation}
With \(d=\max\{d_W,d_V\}\), for every \(n\ge1\) and
\(a,b\in\{\SR,\NS\}\),
\begin{equation}\label{eq:errorfinite}
 \left|\frac{b_n^{a,b}(W,V)}n-E(W,V)\right|
      \le C\frac{\log(2d)}{\sqrt n}
\end{equation}
for an absolute constant \(C\). There is no restriction on the
output alphabet sizes or the smallest positive transition
probabilities.
\end{theorem}

The difference \(F_{WT}-F_{VT}\) equals \(F_W-F_V\).
In \eqref{eq:formula}, however, the majorant is taken before
subtraction. The distinction will control all the reversals.

\subsection{Integer messages and a real budget}
Define a real-valued cost
\begin{equation}\label{eq:K}
 \begin{aligned}
 \K_X(u)=\min_{k_z\ge0}\ &\sum_z k_z\\
 \text{subject to }\ &\sum_z\min\{X_i(z),k_z\}\ge u
                                     \quad\text{for every } i .
 \end{aligned}
\end{equation}
The variables form a common upper bound on the entries used to
cover each row. At \(u=1\), \(\K_X(1)=\sum_z\max_i X_i(z)
=2^{C_\infty(X)}\).

In a shared-randomness protocol a common random seed selects an
encoder and decoder. In a non-signaling protocol with \(k\) messages
one may use a correlation \(P(a,z|i,b)\) with \(a,b\in\{1,\ldots,k\}\).
Its \(a\)-marginal is independent of \(b\), and its \(z\)-marginal
is independent of \(i\). The sender transmits \(a\) and the receiver
uses \(b=a\). The one-shot characterization of \cite{CLMW,OCCB}
gives
\begin{equation}\label{eq:ceil}
 \M^\NS(X\Id_h,u)=\lceil h\K_X(u)\rceil,\qquad h=1,2,\ldots .
\end{equation}
Indeed an implemented channel \(Z\) must have \(Z_i(z)\le kQ(z)\)
for a single probability law \(Q\), the average of the \(k\)
receiver marginals. Conversely, for \(k>1\),
\[
 P(a,z|i,b)=
 \begin{cases}
 Z_i(z)/k &a=b,\\
 (kQ(z)-Z_i(z))/(k(k-1))&a\ne b
 \end{cases}
\]
implements any such \(Z\). For \(k=1\) all rows must agree.
Under the cap \(kQ\) one fills \(\min\{X_i,kQ\}\) and then adds any
remaining mass under the cap. Total variation equals one minus
overlap. This proves \eqref{eq:ceil} for \(h=1\). Disjoint output
labels split \eqref{eq:K} into \(h\) identical problems.

\begin{lemma}\phantomsection\label{lem:round}
For \(B(d)=3+2\ln(2d)\),
\[
   \M^\NS(X,u)\le\M^\SR(X,u)\le B(d_X)\M^\NS(X,u).
\]
When \(\K_X(u)\le1\), both integer costs are one.
\end{lemma}
\begin{IEEEproof}
We show that each \(Z_i\le kQ\) as above is simulated exactly
with at most \(2k+\lceil2k\ln(2d_X)\rceil\) messages using
shared randomness. For any real matrix of rewards order each
row's outputs by decreasing reward, fixing a tie rule. In each
row mark the first prefix of \(Q\)-mass at least \(1/(2k)\).
Some fixed set of \(\lceil2k\ln(2d_X)\rceil\) draws from \(Q\)
hits every marked prefix, by a union bound. Add \(2k\) fresh
draws and in each row use the earliest available output.
A smaller prefix of mass \(v\) is hit with probability at least
\(1-\e^{-2kv}\ge kv\) for \(2kv\le1\). Thus the selected law
dominates \(Z_i\) on all prefixes. Summing reward differences
shows that one deterministic map of the stated image size
attains at least the total reward of \(Z\).
By separation \(Z\) lies in the convex hull of those maps.
Selecting the map by shared randomness and sending an image
index suffices. For \(k=1\) use the common output law.
\end{IEEEproof}

The dependence on the number of inputs cannot be removed
from the shared-randomness bound. In the universal channel
of \cite[Prop.~19]{CLMW}, the inputs are the \(h\)-subsets of
\(2h\) outputs and each row is uniform on its subset.
The exact real cost is two, but the image of each deterministic
map used in an exact protocol must meet every such subset.
It has size at least \(h+1\), of order the logarithm of the
number of rows.

Set
\[
       A_n=\sup_{0<u\le1}
          \frac{\K_{W^n}(u)}{\max\{1,\K_{V^n}(u)\}} .
\]
For non-signaling assistance on the first side one has exactly
\begin{equation}\label{eq:ceilbonus}
 b_n^{\NS,b}(W,V)=
 \left\lceil\log\sup_{0<u\le1}
              \frac{\K_{W^n}(u)}{\M^b(V^n,u)}\right\rceil .
\end{equation}
This follows from \eqref{eq:ceil} since the right hand side
of \eqref{eq:physical} is an integer, for either sign of \(j\).
In general, with \(L_n=B((d_Wd_V)^n)\),
\begin{equation}\label{eq:rounderr}
     -\log(2L_n)\le b_n^{a,b}-\log A_n
                          \le 1+\log(2L_n).
\end{equation}
The lower bound follows from Lemma~\ref{lem:round} on \(V^n\).
For the upper bound choose \(j=\lceil\log(2L_n A_n)\rceil\).
At full overlap \(A_n\ge d_V^{-n}\), hence
\(2^{j_-}\le d_V^n\). If \(2^{j_-}\K_{W^n}(u)\le1\), one
message suffices. Otherwise its ceiling costs at most twice
this real budget and the rounding loss is at most \(L_n\).
This proves \eqref{eq:physical} for the chosen \(j\).

\subsection{Uniform approximation of the cost curve}
Let \(X_1,\ldots,X_\nu\) be arbitrary independent finite channels.
Their alphabets may vary with the position and the blocklength.
Write \(Z=\prod_i X_i\), \(C_\alpha=\nu^{-1}\sum_i C_\alpha(X_i)\)
and \(F(y)=yC_{1-y}\). For nonnegative costs \(c_i\) define
\begin{equation}\label{eq:scale}
  \rho(c)=\left(1+\sum_{i=1}^\nu c_i(1+c_i)\right)^{1/2}.
\end{equation}
Our choice will be \(c_i=C_\infty(X_i)=\log \K_{X_i}(1)\).
For \(r\ge0\) put
\begin{align}
 U(r)&=\sup_{0<y\le1}\frac{F(y)-r}{y},\label{eq:lowercurve}\\
 L(r)&=\inf_{y<0}\frac{F(y)-r}{y},\qquad L(\infty)=C_\infty .
                                                     \label{eq:uppercurve}
\end{align}
The value of \(U\) may be negative. Both functions equal \(C_1\)
at zero.

\begin{theorem}[Uniform cost curve]\phantomsection\label{th:uniform}
Set \(r=-\nu^{-1}\log u\), \(s=-\nu^{-1}\log(1-u)\) and
\(R=\nu^{-1}\log\K_Z(u)\). For an absolute constant \(C\),
with \(\delta=C\rho(c)/\nu\),
\begin{align}
 0\le R-U(r)&\le\delta &&(0<u\le1/2),\label{eq:low}\\
 0\le L(s)-R&\le\delta &&(1/2\le u\le1).\label{eq:high}
\end{align}
The scale is optimal for every list of cost bounds. More precisely,
fix input sizes \(d_i\) and any \(0\le l_i\le\log d_i\).
The smallest common bound in \eqref{eq:low} and \eqref{eq:high}
valid for all \(X_i\) of these input sizes with \(C_\infty(X_i)\le l_i\)
is comparable to \(\rho(l)/\nu\) with absolute constants.
\end{theorem}

The inverse functions correspond to the error and strong converse
exponents of \cite{OCCB}. The theorem controls both transition
regions in a single block. It allows nonidentical factors and
depends on neither alphabet once the cost bounds are known.
Taking \(l_i=\log d_i\) yields the optimal order
\(\nu^{-1}(1+\sum_i\log^2 d_i)^{1/2}\) given only the input sizes.
The lower bound concerns an individual cost curve. Sharpness
for a difference of two curves is a separate question.

\subsubsection{Reduction to an estimate without small costs}
Appendix~\ref{app:uniform} proves both upper estimates with
\(\rho(c)\) replaced by \(\rho=(\sum_i(1+c_i)^2)^{1/2}\)
and gives the modulus
\begin{equation}\label{eq:modulus}
         0\le L(1/\nu)-U(1/\nu)\le C'\rho/\nu .
\end{equation}
The quantities \(\nu R\), \(\nu U(r)\) and \(\nu L(s)\) are
unchanged by permuting and grouping factors, provided all
normalizations are recomputed for the new number of factors.
Leave factors of cost at least one separate. Collect smaller
ones until their total cost reaches one, and start another group.
Each completed group has cost in \([1,2)\) by additivity.
There is at most one leftover group of cost below one.
Writing \(c_G=\sum_{i\in G} c_i\), this gives
\(\sum_G(1+c_G)^2\le9\rho(c)^2\). This proves the claimed bounds,
including the same improvement in \eqref{eq:modulus}.

\subsubsection{Sharpness for every list of budgets}
If all channels have identical rows, \(\K_Z(u)=u\),
\(U(r)=-r,\ L(s)=0\). This gives a gap \(1/\nu\) in
\eqref{eq:high} at \(u=1/2\). It remains to treat large
\(\rho(l)\). Omit zero-budget factors from the sums in the construction,
keeping the original normalization \(\nu\).
For \(l_i>0\) set
\[
 a_i=\max\{1,\lfloor l_i\rfloor\},\quad
 p_i=\min\{1,l_i\}/16,\quad D^2=\sum_i p_i a_i^2 .
\]
Since \(a_i\ge l_i/2\) for \(l_i\ge1\), one has
\((\rho(l)^2-1)/128\le D^2\le(\rho(l)^2-1)/16\).
Use erasure channels that reveal one of \(2^{a_i}\) inputs with
probability \(p_i\) and otherwise output an erasure. Pad the
input alphabet by repeating rows as needed. This preserves
all costs and capacities. For \(l_i\ge1\) the cost is at most
\(a_i\), and for \(l_i<1\) it is \(\log(1+p_i)\le l_i\).

Let \(S=\sum_i a_i Z_i\) with independent \(Z_i\sim\Bern(p_i)\).
For \(u=1/2\) the real cost is
\[
 \min_{0\le f\le1,\ \E f(S)\ge1/2}\E[2^S f(S)].
\]
Before padding, average the caps under independent permutations of the
input symbols at each position, with corresponding permutations
on the revealed symbols. Each erasure pattern costs \(2^S\)
per unit covered, and patterns of equal cost can be grouped.
By symmetry in \eqref{eq:sibson}, a factor has profile
\[
       -(1-y)\log\big(1-p_i+p_i 2^{-a_i y/(1-y)}\big).
\]
The log-sum inequality bounds this above by
\[
       (1-y)D(\Bern(v_i)\Vert\Bern(p_i))+yv_i a_i .
\]
Thus \(\nu U(1/\nu)\le\sum_i v_i a_i\) whenever the sum
of these binary divergences is at most one.

Suppose first \(a_i<D/20\) for every \(i\).
Use \(v_i=p_i(1-1.06 a_i/D)\). Then \(v_i>.94p_i\),
and the sum of the divergences is at most
\[
            \frac{1.06^2}{2(\ln2)(.94)(15/16)}<1
\]
by Taylor's theorem. Write \(\mu=\E S\). As \(\Var S\le D^2\),
the one-sided Chebyshev inequality gives
\(\Pr(S<\mu-1.02D)\le1/(1+1.02^2)<1/2-1/128\).
Consequently
\[
 \log\K_Z(1/2)\ge\mu-1.02D-7,\quad
 \nu U(1/\nu)\le\mu-1.06D.
\]
If some \(a_j\ge D/20\), then \(l_j\ge1\) for large \(D\).
Keep \(D\) as defined above but change the reveal probabilities
to \(3/5\) at \(j\) and zero elsewhere. These channels still
meet the budgets. Take \(v_j=1/4\), \(v_i=0\) elsewhere.
The divergence is below one, hence \(\nu U(1/\nu)\le a_j/4\).
At least \(1/10\) of the covered mass must come from a reveal,
so \(\log\K_Z(1/2)\ge a_j-\log 10\). Both cases give a gap
at least a constant times \(D/\nu\) for large \(D\).

\subsection{Proof of Theorem~\ref{th:formula}}
Use subscripts \(W,V\) on the functions \eqref{eq:lowercurve}
and \eqref{eq:uppercurve} for the respective single channels.
By Theorem~\ref{th:uniform}, \(n^{-1}\log A_n\) differs by at
most \(O(\log(2d)/\sqrt n)\) from the larger of
\begin{align}
 &\sup_{r\ge0}\left\{U_W(r)-[U_V(r)]_+\right\},\label{eq:small}\\
 &\sup_{s\ge0}\left\{L_W(s)-L_V(s)\right\}.\label{eq:large}
\end{align}
Indeed each half of the cost curve tests all exponents from
\(1/n\) upwards. The missing interval costs the same order by
\eqref{eq:modulus} and monotonicity. The one-message floor gives
the positive part in \eqref{eq:small}. On the large-overlap
side \(L_V\ge0\), so taking a positive part cannot enlarge
the approximation error.

For any continuous \(f\) on \([0,1]\),
\begin{equation}\label{eq:envelope}
 \HH f(x)=\max_{\mu:\int y\,\dd\mu\le x}\int f\,\dd\mu,
\end{equation}
over probability measures. This is the upper boundary of the
convex hull of the graph, maximized over means at most \(x\).
It is equivalently the infimum of nondecreasing affine majorants.
As \(F_V(0)=0\), their intercepts \(r\) are nonnegative and the
least possible slope at that intercept is \([U_V(r)]_+\).
Exchanging the two suprema in \eqref{eq:small} now gives the
supremum in \eqref{eq:formula}.

On \(y\le0\) the function \(F_X\) is concave by
\eqref{eq:variational} below. At \(y<0\) a supporting line has
nonnegative intercept \(s\) because \(F_X(0)=0\).
Its slope is the greatest admissible slope at intercept \(s\),
namely \(L_X(s)\). Therefore
\[
 C_{1-y}(X)=\sup_{s\ge0}\{L_X(s)+s/y\},\qquad y<0 .
\]
Taking differences of suprema, and conversely differences of the
infima defining \(L_X\), proves that \eqref{eq:large} is \(M(W,V)\).
Continuity accounts for orders one and infinity. Finally
\(\log(2L_n)/n=O(\log(2d)/\sqrt n)\) in \eqref{eq:rounderr},
which completes the proof.

For later use, if \(W,V\) each have at most \(d\) inputs and this
bound also holds for \(R,T\), take \(\nu=n(m+2)\) in
Theorem~\ref{th:uniform} and multiply the normalized error by
\(m+2\). Setting \(X=WRT^m\), \(Y=VRT^m\) and using
\eqref{eq:rounderr} as before gives
\begin{equation}\label{eq:joint}
 \left|\frac{b_n^{a,b}(X,Y)}{n}-E(X,Y)\right|
 \le C\log(2d)\sqrt{\frac{m+2}{n}} .
\end{equation}

\section{Optimizing Over All Auxiliary Channels}\label{sec:compact}

In this and the next section \(W,V\) are arbitrary fixed finite
targets. Any previously installed common channel can be absorbed
into both targets. Abbreviate
\[
 \begin{split}
 A&=F_W,\quad B=F_V,\quad M=M(W,V),\\
 \Delta(y)&=C_{1-y}(W)-C_{1-y}(V),\qquad 0\le y\le1.
 \end{split}
\]
Then \(A-B=y\Delta\) and \(\Delta(0)\le M\). The value
\(\Delta(1)\) is unrestricted. For \(g=F_T\) set
\[
       H_m=\HH(B+mg),\qquad e_m(T)=E(WT^m,VT^m).
\]
By additivity and \eqref{eq:formula},
\begin{equation}\label{eq:reading}
  e_m(T)=\max\left\{ M,\sup_{0<y\le1}
            \frac{A(y)+mg(y)-H_m(y)}{y}\right\}.
\end{equation}
The quotient at \(y\) is at most \(\Delta(y)\). Adding a constant
to \(g\) has no effect. Adding a linear function can affect
the answer because the supporting slopes must be nonnegative.

\subsection{Finite data}
Let \(D\subset[0,1]\) be finite with \(0\in D\). The point 1 is
optional. For heights \(h:D\to\R\), define
\(\HH_D\) by \eqref{eq:envelope} with measures supported on \(D\).
Define \(e_m[D,h]\) by \eqref{eq:reading}, replacing \(g\) by
\(h\), \(\HH\) by \(\HH_D\), and the supremum by a maximum over
positive abscissae in \(D\). An empty maximum is \(-\infty\).
Both majorants are given by the largest value among enclosing
chords and values at single points to the left, including the
abscissa itself. This follows by taking an extreme probability
law with one mean constraint. We first show that arbitrary
finite data are relevant to actual channels.

\begin{lemma}[Localized profiles]\phantomsection\label{lem:peak}
For \(0<x<1\), \(a\ge3\), there is a rational symmetric channel
\(Q\) with \(q\) inputs and outputs such that, for \(0\le y\le1\),
\begin{align}
 F_Q(x)&\ge a,\label{eq:peak1}\\
 F_Q(y)&\le a+C2^{-a}-c\min\{v^2,|v|\},\quad
                v=a(y-x).\label{eq:peak2}
\end{align}
Here \(c,C>0\) are absolute. If \(x\ge c_0>0\) and
\(1-x\ge c_0/B_0\), \(B_0\ge1\), with \(a\ge 2B_0/c_0\), one
can take \(\log q=O_{c_0}(a)\), and specify each entry with
\(O_{c_0}(aB_0)\) bits.
\end{lemma}
\begin{IEEEproof}
Choose \(0<p<1\) with
\[
 a_1=\frac{a-\log p}{x},\quad
 a_2=\frac{a-\log(1-p)}{1-x},\quad p a_1=(1-p)a_2.
\]
Indeed \(p(a-\log p)\) increases continuously from 0 to \(a\)
and \((1-p)(a-\log(1-p))\) decreases from \(a\) to 0.
The function
\[
 f(y)=-\log\left(2^{-a_1 y}+2^{-a_2(1-y)}\right)
\]
has maximum \(a\) at \(x\). For \(z=y-x\),
\[
 2^{a-f(y)}=p\,2^{-a_1 z}+(1-p)\,2^{a_2 z}.
\]
The linear terms cancel. Use the quadratic Taylor lower bound for
the exponential with nonnegative argument and the linear lower
bound for the other term. Since \(p a_1=(1-p)a_2=a+h_2(p)\ge a\),
where \(h_2\) is binary entropy, this gives at least
\(1+(\ln2)^2 a^2 z^2/2\). The quadratic loss for \(|az|\le1\)
extends to a linear loss outside by convexity of \(a-f\).

Take \(q=\lceil 2^{a_1}\rceil\) and round \(2^{-a_2}\) down to a
dyadic number \(\epsilon>0\) with relative error at most
\(2^{-a}\). Send the correct symbol with probability
\(1-\epsilon\) and each other symbol with probability
\(\epsilon/(q-1)\). Symmetry in \eqref{eq:radius} gives
\[
  2^{-F_Q(y)}
     =q^{-y}(1-\epsilon)^{1-y}
           +(1-1/q)^y\epsilon^{1-y}.
\]
Both terms are between \(1-C2^{-a}\) times their counterparts
in \(2^{-f(y)}\) and the counterparts themselves, with log error
\(O(2^{-a})\). This proves the first claims.
The identity \(x=p(a-\log p)/(a+h_2(p))\) implies
\(|x-p|\le1/a\). In the indicated range \(a_1=O_{c_0}(a)\)
and \(a_2=O_{c_0}(a B_0)\). A dyadic mesh of step
\(2^{-\lceil a_2+a\rceil-1}\) suffices.
\end{IEEEproof}

For channels with disjoint input and output labels write
\(\bigoplus_j Q_j\) for their disjoint union, with the input
selecting a branch and the output revealing its label. Optimizing
the label probabilities in \eqref{eq:radius} gives
\begin{equation}\label{eq:sum}
 F_{\oplus_j Q_j}(y)=y\log\sum_j 2^{F_{Q_j}(y)/y}
                         \quad(0<y\le1).
\end{equation}
Indeed a mass \(w_j\) in the reference law adds
\(-\log w_j\) to every branch divergence. For \(y\le1\)
the right hand side lies between \(\max_j F_{Q_j}(y)\)
and \(\log\sum_j 2^{F_{Q_j}(y)}\).

\begin{lemma}[Realization]\phantomsection\label{lem:realize}
For any \(D,h\) as above, there are strictly positive rational
channels \(T_k\) such that \(e_m(T_k)\to e_m[D,h]\) simultaneously
for every fixed integer \(m\ge1\).
\end{lemma}
\begin{IEEEproof}
Apply Lemma~\ref{lem:peak} at each \(x\in D\) with
\(a=k+h(x)\), moving 0 to \(k^{-1/2}\) and 1, if present, to
\(1-k^{-1/2}\). Denote the moved points by \(x_k\).
Take the disjoint union \(T_k^0\).
For \(g_k=F_{T_k^0}-k\), \eqref{eq:peak2} and \eqref{eq:sum}
show that along every \(y_k\to x\),
\begin{equation}\label{eq:hypo}
 \limsup_k g_k(y_k)\le
 \begin{cases}
 h(x)&x\in D,\\
 -\infty&x\notin D .
 \end{cases}
\end{equation}
At each \(x_k\) the corresponding height converges to \(h(x)\).
Mix the output with an independent uniform symbol with a sufficiently
small positive rational probability. This decreases every capacity
weakly by data processing. At the finitely many \(x_k<1\) choose
it small enough that the loss is at most \(1/k\), by continuity
at each positive order. Thus \eqref{eq:hypo} and the recovery
property still hold for \(g_k=F_{T_k}-k\).

At any \(y_k\to y>0\), \(\HH(B+mg_k)(y_k)\) converges to
\(\HH_D(B+mh)(y)\). For the upper bound take a supporting line
of the finite majorant with nonnegative slope at \(y\) and
raise it by any fixed positive amount. By compactness and
\eqref{eq:hypo}, this line majorizes \(B+mg_k\) eventually.
For the lower bound transfer an optimizing law on \(D\) to its
recovery points. If its mean exceeds \(y_k\), move a vanishing
fraction of its mass to the recovery point of zero. This works
also at \(y=1\). In \eqref{eq:reading} any maximizing sequence
approaching 0 contributes at most \(\Delta(0)\le M\) in the limit.
The remaining points are handled by \eqref{eq:hypo}, with equality
at recovery points. This proves the assertion.
\end{IEEEproof}

\subsection{Exact compression}
Let \(K_\Delta\) be the largest number of components of
\(\{\Delta>t\}\) over \(t\in\R\). This number is finite.
Indeed \eqref{eq:sibson} is definable in the real exponential
field. Separate zero entries, express real powers of positive
numbers by exponentials and logarithms, and quantify over the
finite-dimensional simplex. Use limiting orders separately.
By o-minimality and the monotonicity theorem \cite{Wilkie,Dries},
\(\Delta\) has finitely many intervals of monotonicity. This
argument also shows that for fixed \(W,V,T\) the sign of
\(e_m(T)\) is eventually constant, possibly zero. In fact the
chord formula makes \eqref{eq:reading} definable in the positive
real parameter \(m\), and each sign set is a finite union of
intervals and points.

Both \(A\) and \(B\) are Lipschitz. For example, for a fixed
input law in \eqref{eq:sibson}, set
\(b_z(\beta)=\log\sum_i p_i V_i(z)^\beta\), omitting inactive
outputs, and normalize \(2^{b_z/\beta}\) to a law \(q_z\).
At \(y=1-\beta\) the derivative of the corresponding profile
is \(H(q)+\sum_z q_z b_z'(\beta)\).
The derivatives \(b_z'\) lie between the log of the smallest
positive entry and zero. These uniform secant bounds persist
under the maximum over input laws and continuous extension to
the endpoints.

\begin{theorem}[Finite representation]\phantomsection\label{th:compact}
Fix any \(N\) positive integer positions \(m_i\). Put
\[
 \begin{split}
 k&=(2K_\Delta+1)N,\qquad L_B=\operatorname{Lip}(B),\\
 D_0&=\max\{\|B\|_\infty,\ \|(A(y)-My)_+\|_\infty\}.
 \end{split}
\]
The closure of the vectors \((e_{m_i}(T))_{i=1}^N\) over all
finite \(T\) is exactly the image of the compact parameter set
\begin{equation}\label{eq:parameter}
 0=x_0\le x_1\le\cdots\le x_k\le1,\quad
                  -D_0\le h_j\le 2kL_B
\end{equation}
under the finite evaluations \((e_{m_i}[D,h])_i\).
Here \(D=\{x_j\}\) and coincident nodes retain their largest
height. The same closure is obtained with strictly positive
rational \(T\).
\end{theorem}
\begin{IEEEproof}
\emph{Selecting nodes.}
Fix an actual auxiliary. For position \(m\) write \(t=e_m(T)\).
If \(t>M\), the supremum in \eqref{eq:reading} is attained at
some positive \(x\), since at zero its upper limit is at most
\(\Delta(0)\le M\). Retain one such witness. On each component
of \(\{\Delta>t\}\) the majorant \(H_m\) is strictly above
\(B+mg\). It is affine on the containing gap, between two
contacts or constant from a left contact to the right endpoint.
Indeed, for an optimal two-point chord at a noncontact point,
concavity forces contact at both ends and equality on the entire
chord. For a single contact strictly to the left, monotonicity
and concavity force constancy from that contact onwards.
Retain the contacts for this gap. Take the union over the
positions and include 0. At most \(k+1\) nodes are required.

Set \(h=g|_D\). The restricted majorant cannot increase, so
the retained witnesses and \(M\) prevent a decrease of the
readings. At a node with \(\Delta\le t\) the same-point upper
bound prevents an increase. At any other node the retained
contacts force the restricted majorant to have its old value.
Thus all \(N\) readings are unchanged.

\emph{Bounding the heights.}
After subtracting a constant, assume
\(\bar h(0)=0\), where \(\bar h=\HH_D h\).
At distinct nodes write \(d_j=\bar h(x_j)-h_j\).
First replace \(d_j\) by \(\min\{d_j,D_0\}\).
The old majorant of \(B+mh\) dominates \(m\bar h\), since
\(B\ge0\). At a raised node the new B datum is at most
\(m\bar h\), and the new A datum is at most \(m\bar h+Mx_j\)
for every \(m\ge1\). Thus neither the majorant nor the readings
change. The majorant of the heights themselves is also unchanged.

The polygon \(\bar h\) is constant after its last node. Write
\[
 \bar h(x)=\sum_{j\ge1}c_j\min(x,x_j),\qquad c_j\ge0,
\]
using the downward jumps of slope, with final slope zero.
Replace every \(c_j>2L_B\) by \(2L_B\), keeping the capped
depths. Each altered node was a contact for \(h\), hence has
depth zero. It is a contact of the B data for every \(m\ge1\)
both before and after the change. Indeed the line of slope
\(m\) times the average of the neighboring slopes of the
polygon, through the B datum there, supports the data
because the half-jump times \(m\) dominates \(L_B\). This proof also
works at the last node with the added zero slope.

Between two such contacts, including 0 as the first one, the
majorant is the ordinary concave majorant of the local data.
This follows from the chord description, or by splitting
chords at the contacts. Beyond the last altered node it is
the local nondecreasing concave majorant. The height change
is affine on each intervening interval and constant on the
last part. It therefore cancels exactly from each quotient.
The new heights satisfy \eqref{eq:parameter}.

\emph{Closedness.}
The finite evaluation map is continuous with the stated
coincidence convention. For a convergent list of parameters
and \(y_i\to y>0\), use compactness of the optimizing weights
in \eqref{eq:envelope} for the upper bound on majorants. For
the reverse bound transfer limiting weights to corresponding
nodes, choosing a representative of greatest limiting height
at a coincidence. Repair any excess mean by moving a vanishing
fraction to zero. For the readings, the maximum over merging
nodes selects the same greatest height, and nodes approaching
zero contribute at most \(M\) in the limit. Padding with repeated
nodes is allowed. This proves that the parameter image is closed.
Lemma~\ref{lem:realize} proves the reverse inclusion and the
assertion for positive rational channels.
\end{IEEEproof}

In particular the optimal margin in \eqref{eq:opt} is a
maximum in a finite-dimensional optimization with \(O_{W,V}(N)\)
variables, even though no bound was placed on the size of the
auxiliary. This is a representation theorem. It does not require
a finite channel to attain a boundary optimum.
\subsection{One auxiliary for every pair of targets}
A single common channel can test whether the comparison is
preserved under \emph{all} common channels. Set
\[
 D(W,V)=\max_{0\le\alpha\le\infty}
                     \{C_\alpha(W)-C_\alpha(V)\}.
\]
For a probability vector \(p\), let \(Q(p)\) have the cyclic
shifts of \(p\) as its rows.

\begin{theorem}[Universal comparison]\phantomsection\label{th:probe}
For every pair of targets,
\begin{equation}\label{eq:probe}
          \sup_{S\ \mathrm{finite}} E(WS,VS)=D(W,V).
\end{equation}
A fixed \(T\) satisfies \(e_m(T)\to D(W,V)\) for \emph{every}
pair precisely when \(F_T\) is nondecreasing and strictly
concave on \([0,1]\). In this case convergence is monotone.
The channel \(T_*=Q(2/3,1/3,0)\) has this property with error
\(O_{W,V}(1/m)\), and both alphabet sizes are minimal. If any finite \(S\)
attains \eqref{eq:probe}, so do all sufficiently large powers
of \(T_*\). For some targets the order \(1/m\) is sharp and no
finite \(S\) attains the supremum.
\end{theorem}
\begin{IEEEproof}
The upper bound is the same-point bound in \eqref{eq:reading}.
For \(g=F_T\) nondecreasing and concave,
\(H_{m+1}\le H_m+g\), proving monotonicity.
At fixed \(x>0\), take a maximizing law \(\pi_m\) for \(H_m(x)\)
in \eqref{eq:envelope}. Then
\[
 0\le m\left(g(x)-\int g\,\dd\pi_m\right)
             \le\int B\,\dd\pi_m-B(x).
\]
If \(g\) is strictly concave, hence strictly increasing, every
weak limit point is the unit mass at \(x\) by Jensen's inequality.
The right side tends to zero. Thus \(H_m(x)-mg(x)\to B(x)\),
which proves sufficiency by \eqref{eq:reading}.

For \(T_*\), symmetry gives
\[
 g(y)=y\log3-\log\big((2/3)^{1-y}+(1/3)^{1-y}\big).
\]
We have \(g'(1)=1/2\) and \(g''\le-\kappa\) for
\(\kappa=2(\ln2)/9\).
For any feasible law in \eqref{eq:envelope} put
\(v^2=\int(y-x)^2\,\dd\pi(y)\).
The excess \(H_m(x)-mg(x)-B(x)\) is bounded by
\(\sup_v\{L_B v-m\kappa v^2/2\}=O_V(1/m)\).
If \(D>M\), test a fixed positive maximizer of \(\Delta\).
If \(D=M\), equality already holds. This proves the rate and
\eqref{eq:probe}.

In fact, for \(D>M\), a finite maximizer exists precisely
when at some maximizer \(x>0\) of \(\Delta\) one has
\begin{equation}\label{eq:quad}
 B(y)\le B(x)+a(y-x)+b(y-x)^2
\end{equation}
for finite \(a,b\) and all \(y\). If \(S\) attains \(D\),
a witness \(x\) gives contact of \(B+F_S\) with its majorant.
At an interior contact take a supporting line and subtract a
smooth local lower bound on \(F_S\) touching it at \(x\).
Such a bound is obtained by fixing a maximizing input law
in \eqref{eq:sibson} and omitting inactive outputs.
Taylor's theorem gives \eqref{eq:quad} locally, hence globally
on increasing \(b\). At \(x=1\) Lipschitz continuity suffices.
Conversely add \(mF_{T_*}\) to \eqref{eq:quad}. For large \(m\)
its curvature absorbs \(b\) and \(a+mF_{T_*}'(x)\ge0\).
The resulting supporting line forces contact and gives equality.

To test necessity of the profile conditions at any \(x\in(0,1)\),
take
\(P=Q(1/2,1/2,0)\) and \(J=Q(1-2t,t,t)\).
Choose \(0<t<1/3\) with \(C_{1-x}(J)=\log(3/2)=C_{1-x}(P)\).
This is possible by continuity between a noiseless and a
constant channel. Write \(U\) for the channel with all rows
of both \(P\) and \(J\). The uniform law is a common center
by symmetry, so \(C_\alpha(U)=\max(C_\alpha(P),C_\alpha(J))\).
For \(W=PJ,\ V=U^2\), the difference at every order is
\(-|C_\alpha(P)-C_\alpha(J)|\). Hence
\[
 A=F_P+F_J,\qquad B=A+|F_P-F_J|.
\]
The profile \(F_J\) is strictly concave by the log-sum formula
for a nonuniform positive row. It crosses the line \(F_P\)
transversely at \(x\), from above. Thus \(M<0\),
\(D=0\), and \(\Delta\) has its unique maximum at \(x\).
The function \(B\) has an upward corner there.
Outside any neighborhood of \(x\), the continuous same-point
bound \(\Delta\) is uniformly negative.

If \(g(x)<\HH g(x)\), this gap stays positive near \(x\),
and \(H_m\ge m\HH g\) excludes convergence to zero. Otherwise,
for universality we must have \(g=\HH g\) everywhere by varying
\(x\) and using continuity. If \(g\) is affine on a nontrivial
interval, choose \(x\) in its interior. A short chord of \(B\)
across \(x\) lies strictly above \(A\) near \(x\). The term
\(mg\) cancels from this chord for every \(m\), again excluding
convergence. This proves necessity. With two inputs, either a
common output gives \(F_T(1)=0\), or the input is recoverable
and \(F_T(y)=y\). With two outputs, absence of a common output
requires the channel to contain both deterministic rows, giving \(F_T(y)=y\).
A one-symbol alphabet is trivial.

The corner violates \eqref{eq:quad}, proving nonattainment.
For example \(t=1/18\) gives \(x=1/2\), since the three square
roots of the row probabilities sum to \(\sqrt2\).
Finally take \(T=T_*\).
The chord of \(B+mg\) through \(x\pm h\) exceeds \(A+mg\)
throughout that interval by at least
\(c h-C(1+m)h^2\), by transversality and the second derivative
bound on \(A+mg\). Outside the interval \(\Delta\le-c'h\)
for small \(h\). Taking \(h=c''/(1+m)\) with small \(c''>0\)
gives the matching lower bound on the error.
\end{IEEEproof}

In particular \(E(WS,VS)\le0\) for every finite \(S\) if and
only if all \ren\ capacities of \(W\) are at most those of \(V\).
It suffices to check the powers of \(T_*\).

\section{A Dichotomy for Arbitrary Targets}\label{sec:dichotomy}

Keep the notation of \eqref{eq:reading}. If \(M\ge0\) there
is no strictly negative reading. Suppose \(M<0\). Call the
components of \(\{\Delta>0\}\) and \(\{\Delta<0\}\) the positive
and negative intervals, respectively, in the relative topology of
\([0,1]\). For a positive interval \(I\) let \(l(I),r(I)\) count
negative intervals on its left and right. Set
\[
                  D_*=\sum_I l(I)(r(I)+1).
\]
The extra one accounts for a terminal horizontal segment.
We count changes of sign after deleting ties. A strict
length-\(N\) pattern requires all \(N\) positions to be nonzero.

\subsection{Two kinds of overlap}
Consider the following tests, each requiring an intersection
containing an interval of positive length.
\begin{enumerate}
\item[\rm (S)] Choose a negative point \(a\), a positive
interval \(I\) and a negative interval \(J\) with \(I\) between
\(a\) and \(J\). Test the ranges
\begin{equation}\label{eq:slope}
 \left\{\frac{A(x)-B(a)}{|x-a|}:x\in I\right\},\quad
 \left\{\frac{B(z)-B(a)}{|z-a|}:z\in J\right\}.
\end{equation}
\item[\rm (H)] Choose a negative interval \(J\) to the left of
a positive interval \(I\). Test the ranges
\begin{equation}\label{eq:height}
                        A(I),\qquad B(J).
\end{equation}
\end{enumerate}
Test (S) compares secant slopes from a common point. Test (H)
compares heights. An intersection at just one value does not
pass either test.

\begin{theorem}\phantomsection\label{th:dichotomy}
For \(M<0\), the following conditions are equivalent.
\begin{enumerate}
\item At least one of (S) and (H) passes for some choice of
the indicated points and intervals.
\item For every \(N\) every length-\(N\) sign pattern is
attainable by one finite \(T\), which may be taken strictly
positive and rational.
\item Some finite \(T\) produces at least \(D_*+1\) rises.
\end{enumerate}
If the tests fail, every \(T\) gives at most \(2D_*+1\) sign
changes. If one passes, the best margin for each pattern satisfies
\begin{equation}\label{eq:unweighted}
 \sup_T\min_m \sigma_m e_m(T)
        \asymp_{W,V}\left(1+\sum_{i\in J(\sigma)}i\right)^{-1},
\end{equation}
where the minimum ranges from 1 to \(N\). In particular the
worst optimal margin is of order \(N^{-2}\).
\end{theorem}

\subsection{Necessity}
Let \([B]_{l,r}\) denote the affine function through the B data
at \(l,r\), and write \([B]_{l,\infty}=B(l)\) for the constant
function. Use the same notation for other functions.
If \(e_m<0\), each positive interval lies in a gap between \(H_m\)
and \(B+mg\). Its left contact \(l\) has \(\Delta(l)<0\),
including \(l=0\). If there is a right contact \(r\), then
\(\Delta(r)<0\) as well. Otherwise take \(r=\infty\).
The majorant is the corresponding chord on the gap, constant
in the latter case.

Let \(e_n>0\) with positive witness \(x\) in this interval.
For its contacts at \(m\), the affine function
\begin{equation}\label{eq:line}
 A(x)-[B]_{l,r}(x)+t\big(g(x)-[g]_{l,r}(x)\big)
\end{equation}
is negative at \(m\) and positive at \(n\), since \(H_n\)
dominates that chord or left value. Thus
\begin{align}
 m<n&\ \Longrightarrow\ A(x)<[B]_{l,r}(x),\label{eq:rise}\\
 m>n&\ \Longrightarrow\ A(x)>[B]_{l,r}(x).\label{eq:fall}
\end{align}
Label each rise by the interval of its positive witness and the
two negative intervals of the preceding contacts, using an
extra right label for \(\infty\). Among \(D_*+1\) rises there
are two with the same label, at \(m_1<n_1<m_2<n_2\). Denote
the witnesses by \(x_i\) and the two chords by \(q_i\).
Applying \eqref{eq:rise}--\eqref{eq:fall} three times yields
\[
          q_1(x_1)>A(x_1)>q_2(x_1),\qquad q_2(x_2)>A(x_2).
\]
If the label is horizontal, \(B(l_1)>A(x_1)>B(l_2)>A(x_2)\).
Continuity on the two intervals gives (H).
Otherwise \(q_1-q_2\) is affine, so at one endpoint \(z\) of the
first chord, \(B(z)>q_2(z)\). Take \(a\) to be the opposite
endpoint of the second chord and \(J\) the negative interval of
\(z\). Write \(q_2(y)=B(a)+k|y-a|\) on the common side.
The first range in \eqref{eq:slope} straddles \(k\). The second
contains \(k\) and a strictly larger value. This gives (S).

\subsection{Interpolating numerical readings}
For \(s\in\R^N\) put
\begin{equation}\label{eq:norm}
 \begin{split}
  \VV_N(s)&=\max_i |s_i|+\sum_{j=2}^{N-1}j|\delta_j|,\\
  \delta_j&=s_{j+1}-2s_j+s_{j-1}.
 \end{split}
\end{equation}
We prove that when either test passes, a fixed multiple of the
unit ball of \(\VV_N\) lies in the closure of the attainable
vectors, with the same multiple for every \(N\).

Choose compact subintervals \(I_0,J_0\) in the interior of
\([0,1]\) on which the tested ranges both contain
\([k_*-\rho,k_*+\rho]\), \(\rho>0\). This is possible by
shrinking the overlap if necessary. In (S) put
\(d(y)=|y-a|\) on these intervals and \(b=B(a)\). In (H) put
\(d(y)=1,\ b=0\). In either case let \(d_*\) be the common
affine extension, \(v(x)=x/d(x)\) on \(I_0\), and choose
\(L\ge\max(1,\max_{I_0} v)\).
Take \(\epsilon>0\) such that \(4L\epsilon<\rho\) and
\(2\epsilon\) is smaller than \(-M\), \(\min_{I_0}\Delta\),
\(-\max_{J_0}\Delta\), and, in (S), \(-\Delta(a)\).

For \(\VV_N(s)\le1\) interpolate \(s\) linearly, first assuming
\(N\ge2\). Define
\[
 P(t)=k_*+\epsilon L\left(2t+
                 \sum_{j=2}^{N-1}|\delta_j|(t-j)_+\right).
\]
Both \(P\) and \(P+\epsilon v(x)s\), for every \(x\in I_0\),
are convex by their slope increments. Write the pieces on
\([i,i+1]\) as \(P=K_i+S_it,\ s=B_i+D_it\). Then
\[
 |K_i-k_*|\le\epsilon L,\qquad |B_i|\le3
\]
by \eqref{eq:norm}, \(B_1=2s_1-s_2\), and
\(B_{j-1}-B_j=j\delta_j\).
Select one node \(z_i\in J_0\) and one \(x_i\in I_0\) per piece,
with heights specified by
\begin{align}
 (B(z_i)-b)/d(z_i)&=K_i,\notag\\
 h(z_i)&=d(z_i)S_i,\notag\\
 (A(x_i)-b)/d(x_i)&=K_i+\epsilon v(x_i)B_i,\label{eq:near}\\
 h(x_i)&=d(x_i)(S_i+\epsilon v(x_i)D_i).\notag
\end{align}
The equation for \(x_i\) has a solution by the intermediate
value theorem, since its right side stays strictly within the
specified range. Repeated nodes have consistent heights. Two
supporting lines of the same convex function with equal
intercepts and active at positive arguments have equal slopes.

In (S) give \(a\) height zero. Include 0 if missing, assigning
it a sufficiently small height that its B datum lies under
\(Q_m(y)=b+d_*(y)P(m)\) at all observed \(m\).
On \(J_0\) the selected B data are bounded above by \(Q_m\)
with equality for an active piece. On \(I_0\), convexity gives
\[
       A(x_i)+mh(x_i)-Q_m(x_i)\le\epsilon x_i s_m,
\]
with equality for \(m=i,i+1\). Replacing \(A\) by \(B\)
reduces this left hand side by \(x_i\Delta(x_i)>\epsilon x_i\).

In (S) add \(\gamma y\) to all heights, where \(\gamma\ge0\)
is large enough that \(Q_m(y)+m\gamma y\) is nondecreasing
for every observed \(m\). This produces legitimate upper lines
without changing the inequalities just proved. Each line is
attained at \(a\) and at a far node, so the finite majorant
equals it at all \(x_i\). In (H) the lines are already horizontal.
A left contact at one \(z_i\) and monotonicity force equality
at all \(x_i\). In either case the other nodes are excluded
by the same-point bound or the term \(M\).
We have obtained the readings \(\epsilon s_m\) exactly in the
finite model. Apply Lemma~\ref{lem:realize}. The case \(N=1\)
follows by repeating the value. Scaling a finite sign pattern
into the unit ball and approximating sufficiently closely proves
attainability. Realizing \(D_*+1\) alternating pairs completes
the equivalence in Theorem~\ref{th:dichotomy}.

\subsection{Controlling changes of sign}
The converse estimate will also give constants uniform in
the binary side channel. Let there be \(k>0\) positive intervals
with closures \([a_i,b_i]\), and put \(a_*=\min_i a_i>0\).
Set
\begin{align*}
 G(m)&=\sum_{i=1}^k(H_m(a_i)+H_m(b_i)),\\
 R(m)&=\max_{i,\,x\in[a_i,b_i]}
       \{A(x)+mg(x)-[H_m]_{a_i,b_i}(x)\},\\
 P(m)&=G(m)+R(m).
\end{align*}
At a positive time a witness belongs to a positive interval.
Concavity of \(H_m\) gives \(R(m)\ge a_*e_m\).
At a negative time the majorant is affine on the closure of
each positive interval, including any terminal horizontal
part. Thus \(R(m)\le a_*e_m\) there.

By \eqref{eq:envelope}, \(H_m(x)\) is a maximum of affine
functions of \(m\) with intercepts in \([0,\|B\|_\infty]\).
Endpoint terms in \(G\) are counted with multiplicity. Subtracting
a chord leaves nonnegative coefficients of total weight \(2k-1\).
Consequently \(P,G\) are maxima of lines with intercepts in
\([0,U_*]\), where
\[
 U_*=\max\{2k\|B\|_\infty,\ \|A\|_\infty+(2k-1)\|B\|_\infty\}.
\]
For either function \(Q=P,G\), its secant intercept
\(b_i(Q)=(i+1)Q(i)-iQ(i+1)\) lies between the intercepts of
lines active at its endpoints. It is nonincreasing in \(i\)
because \(b_{i-1}(Q)-b_i(Q)=i\Delta^2 Q(i)\ge0\), where
\(\Delta^2 Q(i)=Q(i+1)-2Q(i)+Q(i-1)\).
In particular
\begin{equation}\label{eq:variation}
              \sum_{i=2}^{N-1}i|\Delta^2 R(i)|\le2U_* .
\end{equation}

For completeness this yields a weighted version. For \(w_i>0\)
let \(K_N=\min\{\VV_N(s):\sigma_i s_i\ge w_i\}\).
This is a linear program after introducing linear bounds for
the absolute values and maximum. Assume \(M<0\) and that at
least one of (S) and (H) passes. Then
\begin{equation}\label{eq:weighted}
 \sup_T\min_i\frac{\sigma_i e_i(T)}{w_i}\asymp_{W,V}K_N^{-1}.
\end{equation}
Indeed the lower bound follows by rescaling a minimizer.
For the upper bound clip \(R\) to \([-1,1]\) by taking
\[
 s_m=\max(P(m),G(m)-1)-\max(G(m),P(m)-1).
\]
The same calculation as \eqref{eq:variation}, now with intercepts
in \([-1,U_*]\), gives \(\VV_N(s)\le 2U_*+3\).
Every nonzero reading retains its sign, with
\(|s_m|\ge c_*|e_m|\) for
\[
 c_*=\min\{a_*,(1+\sup_\alpha |C_\alpha(W)-C_\alpha(V)|)^{-1}\}.
\]
Rescale at any positive weighted margin to obtain the upper bound.

Recall \(J(\sigma)=\{i<N:\sigma_i\ne\sigma_{i+1}\}\).
For unit weights test \(s_i=\sigma_i\). The slope changes
give \(\VV_N(s)\le1+6\sum_{i\in J(\sigma)}i\).
Conversely, for any feasible \(s\) the intercepts \(b_i(s)\)
at successive switches alternate in sign and have absolute
value at least \(2i+1\). For \(N\ge2\), starting at zero
and visiting these intercepts in order gives
\[
 \sum_{i\in J(\sigma)}(2i+1)\le
          |b_1(s)|+\sum_{j=2}^{N-1}j|\delta_j|.
\]
As \(|b_1(s)|\le3\max_i|s_i|\), it follows that
\(1+\sum_{i\in J(\sigma)}i\le2\VV_N(s)\). For a constant
pattern, including \(N=1\), use feasibility directly. This proves
\eqref{eq:unweighted}. Its upper constant only uses \(U_*,c_*\)
and hence stays bounded when the same binary-input channel
is added to both targets. Indeed \(\Delta\) is unchanged and
the profiles increase by at most one.

\section{Proof of the Binary Noise Threshold}\label{sec:binary}

We now return to \eqref{eq:pair}. Write
\(A=F_{WR}\), \(B=F_{VR}\). The functions \(\Delta\) and
the number \(M\) are computed from the original pair, since
the contribution from \(R\) cancels.

\subsection{Separation of the two binary targets}
\begin{lemma}\phantomsection\label{lem:binarypair}
For the pair \eqref{eq:pair},
\begin{align}
  C_\beta(V)-C_\beta(W)&>1/150 &&(1\le\beta\le\infty),
                                               \label{eq:highgap}\\
  C_\alpha(W)-C_\alpha(V)&>\alpha/64
                     &&(0<\alpha\le1/512).\label{eq:lowgap}
\end{align}
The function \(\bar B(y)=F_V(y)+y\) is strictly concave, with
\(\bar B'(y)\ge 1-\log(3/\sqrt5)>0\).
\end{lemma}
\begin{IEEEproof}
Put \(p=1/6,\ \kappa=201/200\).
For each \(r\in\{1/250,1/2\}\), each \(q\) used below and
\(t=\beta-1\), set
\[
\begin{split}
 f_{r,q}(t)={}&p(2p)^t+(1-p)(2-2p)^t\\
 &-\kappa^t\left[r(r/q)^t+
             (1-r)((1-r)/(1-q))^t\right].
\end{split}
\]
Strict positivity at \(t>0\) bounds the row divergence of \(W\)
to \(\Bern(q)\) below \(C_\beta(V)-\log\kappa\), since the
uniform law is a center for \(V\). We will choose one \(q\)
for both rows in each of two order ranges.

A nonzero sum of at most four real exponentials has at most
three real zeros, counted with multiplicity. Divide by one
exponential and apply Rolle's theorem inductively.
In every case \(f(-1)=1-1/\kappa>0\), \(f(0)=0\), and the
values at 1 are
\[
 \begin{array}{c|cc}
     &r=1/250&r=1/2\\ \hline
 q=9/40&688573/4359375&1/279\\
 q=4/13&1942031/450000000&7631/28800 .
 \end{array}
\]
For \(q=9/40\), \(f'(0)>0\) for both rows. In fact the two
exponentiated derivatives satisfy the rational tests
\begin{align*}
 \exp(750 f'_{1/250,q}(0))
 &= (5^5/3^6)^{125}\kappa^{-750}\\
 &\quad{}\cdot (225/4)^3(775/996)^{747}>17,\\
 \exp(6 f'_{1/2,q}(0))
 &= (5^5/3^6)\kappa^{-6}(279/400)^3>7/5 .
\end{align*}
Thus there is a root in \((-1,0)\). Any nonpositive value in
\((0,1)\) would require at least two further zeros there, counting
multiplicities, which is impossible. For \(q=4/13\), the equal
signs at \(-1,1\) and the zero at 0 already account for at least
two zeros on \((-1,1)\). The largest base on the negative side
of the exponential sum is at most \(\kappa\,13/8<5/3\).
Thus \(f\) is positive eventually and cannot vanish on \((1,\infty)\).
The derivative test gives the order-one bound and the strict
base comparison gives the bound at infinity. Now use
\(\log\kappa>1/150\).

For \(0<\alpha<1\), write \(S_\alpha(X)\) for the minimum over
\(p'\) of the sum inside the logarithm in \eqref{eq:sibson}.
For \(W\) use input masses \(1/3,2/3\). In each column the
natural logarithms of the entries have range less than 5.
The second derivative of the log moment generating function
is a tilted variance bounded by \(25/4\). Taylor expansion
around zero therefore gives
\[
 S_\alpha(W)\le
 \big((249/1000)^{1/3}+1/10\big)\e^{25\alpha/8}
 < .73\,\e^{25\alpha/8}.
\]
The power mean is at least the geometric mean, so
\(S_\alpha(V)\ge2\sqrt{p(1-p)}=\sqrt5/3>.745\),
using symmetry. Since \(\log(.745/.73)>1/40\) and
\(\log\e<3/2\), substitution gives \eqref{eq:lowgap}.

Finally
\[
   F_V(y)=y-\log\big(p^{1-y}+(1-p)^{1-y}\big)
\]
is strictly concave and \(F_V'(1)=-\log(3/\sqrt5)\).
This proves the last claim.
\end{IEEEproof}

\subsection{How the overlap enters}
For a binary-input channel \(R\) put \(\eta=\eta(R)\).
For \(0<\eta\le1\) and \(0\le y\le1\) we have
\begin{equation}\label{eq:side}
 \begin{split}
 0\le F_R(y)&\le\min\{y,(1-y)\log(1/\eta)\},\\
 0\le y-F_R(y)&\le\log(1+\eta^{1-y}).
 \end{split}
\end{equation}
For the first bound take in \eqref{eq:radius} the reference law
proportional to the pointwise minimum of the two rows. Each row
dominates \(\eta\) times this law. The second bound follows by
postprocessing the output into the more likely input under a
uniform prior. The two conditional errors add to \(\eta\), so
both are at most \(\eta\). At \(\alpha=1-y>0\) the sum inside
the logarithm of \eqref{eq:sibson} at uniform input for this
postprocessed channel is at most
\(2((1+\eta^\alpha)/2)^{1/\alpha}\).
Use data processing and the endpoint limits.

We also need a Lipschitz bound. Fix an input law \(p\) and put
\begin{equation}\label{eq:augprofile}
 G_p(y)=\min_K\{(1-y)D(K\Vert R\mid p)+y I(p,K)\},
\end{equation}
restricting each row of \(K\) to the corresponding support of
\(R\). This function is concave as an infimum of affine functions.
For \(\eta>0\), take \(K=R\) or take all rows of \(K\) equal
to the normalized common part of the rows of \(R\). Then
\(0\le G_p(y)\le\min\{y,(1-y)\log(1/\eta)\}\). Both endpoints
are zero. Its secant slopes thus lie between \(-\log(1/\eta)\)
and 1. By \eqref{eq:varlow}, \(F_R=\max_p G_p\), so these
bounds pass to \(F_R\). This step uses the maximized value
in \eqref{eq:sibson}, since the two fixed-input quantities
can differ.
For \(\eta=0\) the channel reveals its input and \(F_R(y)=y\).

\subsection{Upper bounds and the noiseless case}
If \(\eta=0\) then \(B=\bar B\) is nondecreasing and concave.
At each fixed \(y>0\), the quotient in \eqref{eq:reading} is a
concave function of the real copy count \(m\ge0\), by
\eqref{eq:envelope}. At \(m=0\) its value is \(\Delta(y)\),
an upper bound at every later time. Thus it is nonincreasing, as is the supremum.
For a pattern containing a rise this implies
\(\Gamma_R(\sigma)\le0\). Equality follows from the two nodes
\(0,x\) of height zero with \(x\in(0,1)\) such that
\(\Delta(x)=0\), which exists by Lemma~\ref{lem:binarypair}.
The finite majorant at \(x\) equals \(B(x)\), yielding zero
at all positions in the limit by Lemma~\ref{lem:realize}.

For every \(R\), the upper bound in \eqref{eq:unweighted}
holds with an absolute constant for the pair \eqref{eq:pair}.
To obtain the additional term in \eqref{eq:cost}, suppose
\(\eta>0\) and there is a rise with margin \(\gamma>0\).
At the positive time choose a witness \(x\) with quotient at
least \(\gamma\). Write \(L=\log(1/\eta)\).
By \eqref{eq:rise} at the earlier negative time,
\[
        B(x)+x\gamma\le A(x)<[B]_{l,r}(x)\le\bar B(x).
\]
The last inequality uses \(B\le\bar B\) and the concavity and
monotonicity of \(\bar B\), also for a horizontal segment.
Hence
\begin{equation}\label{eq:reverse}
                x\gamma<\log(1+2^{-L(1-x)}).
\end{equation}
By \eqref{eq:highgap} and continuity, \(x\) stays bounded away
from zero. If \(1-x\ge1/1024\), \eqref{eq:reverse} gives
\(\gamma\le C/(1+L)\).

If \(1-x<1/1024\), then \(x<1\) since \(\Delta(1)=0\).
By \eqref{eq:lowgap} there can be no negative right contact
and \(l\le1-1/512\). Now \(A(x)<B(l)\), so
\[
 \log(1+2^{-L(1-x)})\ge\bar B(x)-B(x)
        >\bar B(x)-\bar B(l)\ge c_0>0 .
\]
This forces \(L(1-x)\le C\). The row overlap of \(W\) exceeds
\(1/2\), so \(F_W(x)\le1-x\) by \eqref{eq:side}.
Using \(x\gamma\le F_W(x)-F_V(x)\) gives the same upper bound.
Together with \eqref{eq:unweighted} this proves the upper half
of \eqref{eq:binary}.

\subsection{Lower bounds for every pattern}
A pattern without a rise consists of \(j\) initial pluses followed
by minuses. Fix \(x\) with \(\Delta(x)>0\). Give the two nodes
\(0,x\) heights \(0,-xb\). The finite reading at time \(m\) is
\begin{equation}\label{eq:cut}
 \max\{M,\min(\Delta(x),A(x)/x-mb)\}.
\end{equation}
For the all-plus pattern take \(b=0\), which gives the fixed
positive margin \(\Delta(x)\). In all other cases take
\(b=(A(x)/x)/(j+1/2)\). Since \(A(x)/x\ge\Delta(x)\),
the margin is at least \(c/(1+j)\), with a constant independent
of \(R\). This proves the lower bound in the case of no rise.

Suppose henceforth that \(\eta>0\). Put \(B_0=1+L\), and set
\[
 \begin{split}
 k_0&=2^{-14},\qquad J=[k_0/4,1/128],\\
 I&=[1-1/512,1-k_0/(2B_0)] .
 \end{split}
\]
We claim that
\begin{align}
 [k_0,2k_0]&\subset B(J)\cap A(I),\label{eq:window}\\
 \Delta|_J&<-1/400,\qquad \Delta|_I\ge k_0/(128B_0).
                                                     \label{eq:intervalgap}
\end{align}
Indeed \(F_V''\ge-(\ln2)(\log5)^2/4>-1\), so
\(C_{1-y}(V)\ge C_1(V)-y/2\). Together with
\eqref{eq:highgap} and \(C_1(V)>1/3\), this gives the
negative gap and \(B(1/128)>2k_0\). Also \(B(k_0/4)\le k_0/2\).
At the left endpoint of \(I\),
\(A\ge F_W>F_V\ge2(1-y)F_V(1/2)>2k_0\), using concavity
and \(F_V(1/2)>1/16\). At the right endpoint
\(A\le B_0(1-y)=k_0/2\). The positive gap follows from
\eqref{eq:lowgap}. This proves \eqref{eq:window}--\eqref{eq:intervalgap}.

Use one affine line for each maximal run of equal signs.
Let the switches be \(j_1<\cdots<j_s\). Set
\[
  \delta=\frac{k_0}{1024(1+L+\sum_i j_i)},\qquad
  k_1=2k_0,\quad p_1=0,
\]
and recursively
\[
 p_{i+1}=p_i+4\delta,\qquad
 k_{i+1}=k_i-4\delta(j_i+1/2).
\]
All \(k_i\) lie in \([k_0,2k_0]\). At every positive integer
time in run \(i\), the line \(k_i+mp_i\) exceeds each other
line by at least \(2\delta\). This follows by adding consecutive
differences, since the crossing times are \(j_i+1/2\).

For a positive run choose \(x_i\in I\) with \(A(x_i)=k_i\).
For a negative run choose \(x_i\in J\) with \(B(x_i)=k_i\).
In either case set \(h(x_i)=p_i\). Give 0 height zero.
The nodes are distinct. At a plus time let \(U\) be the
winning line value. The winning B datum is below \(U\) by at
least \(x_i\Delta(x_i)>\delta\), and all other B data are at
most \(U-2\delta\). The horizontal majorant \(U-\delta\)
certifies a positive margin at least \(\delta\). At a minus
time the winning B datum is to the left of all nodes in \(I\),
so the majorant is at least \(U\) there. Every A datum on
\(I\) then loses by at least \(2\delta\). On \(J\) use
\eqref{eq:intervalgap}. The term \(M<-1/150\) is harmless.
Lemma~\ref{lem:realize} now proves the lower bound for every
pattern containing a rise. Theorem~\ref{th:compact} gives
the assertion about positive rational auxiliaries. This proves
Theorem~\ref{th:binary}.

\subsection{Stability with respect to the two targets}
The result is stable under sufficiently small perturbations of
both target matrices within the strictly positive binary channels.
Indeed the high-order strict gap is uniform up to infinity.
For example, if all entries change by multiplicative factors
between \(2^{-\epsilon}\) and \(2^\epsilon\), \eqref{eq:sibson}
controls changes in capacity by \(2\epsilon\) for orders at
least two. On bounded positive orders use continuity.

Near order zero, for a strictly positive binary channel \(X\),
write \(S_\alpha(X,p)\) for the power sum in \eqref{eq:sibson}
before optimizing the prior. The function
\[
      -\log S_\alpha(X,p)/(1-\alpha)
\]
extends smoothly to \(\alpha=0,1\), locally uniformly in the
matrix entries and in \(p\in[0,1]\). At zero expand the log
of the inner sum before division by \(\alpha\). At one use
\(S_1=1\). The maximum of this continuous extension equals
\(C_\alpha(X)/\alpha\) by continuity for \(0<\alpha\le1\),
so the low-order separation persists with a smaller constant.
For \(V\) the maximizing prior is uniquely \(1/2\) with
strictly negative second derivative in \(p\) of the objective
there at every order. In the interior this follows by
differentiating the strictly convex power sum at its symmetric
minimum. At zero use the strict convexity of the log sum of
the two weighted geometric means, and at one the strict
concavity of the output entropy. Compactness and the implicit
function theorem therefore preserve an interior smooth maximizer
for nearby channels, with a profile close in \(C^2[0,1]\).
As \(F_V''\) is strictly negative on the closed interval and
\(\bar B'\) is bounded below by a positive constant, both sign
conditions persist. The preceding proof now applies with slightly
smaller gaps and, if needed, a smaller \(k_0\). In particular
symmetry of the perturbed second target is unnecessary.
\section{Reversal with a Binary Symmetric Auxiliary}\label{sec:delay}

Here \(R=V\). Set \(f=F_W,\ h=F_V,\ A=f+h,\ B=2h\)
and \(g_p=F_{\BSC(p)}\). In particular
\begin{equation}\label{eq:bsc}
        g_p(y)=y-\log\big((1-p)^{1-y}+p^{1-y}\big)
\end{equation}
for \(0<p\le1/2\), while \(g_0(y)=y\).
With \(A_m=A+mg_p,\ B_m=B+mg_p\), concavity of \(B_m\) gives
\begin{equation}\label{eq:running}
                  H_m(y)=\max_{0\le z\le y}B_m(z).
\end{equation}
We first isolate the properties of the fixed pair needed for
the proof.

\begin{lemma}\phantomsection\label{lem:cross}
The function \(f\) is strictly concave. The unique zero \(c\)
of \(f-h\) in \((0,1)\) satisfies \(.5879<c<.588\), and
\[
       0<\lambda=-A'(c)<\mu=-B'(c)<1.
\]
Moreover \(f(y)-h(y)<-10^{-4}y\) for \(0<y\le.58\).
\end{lemma}
\begin{IEEEproof}
Put \(a=\ln125,\ b=\ln(249/125),\ t=1-y\).
Use \(u(z)=(1+\e^z)^{-1},\ L(z)=\ln(1+\e^{-z})\) and
\[
 w(y)=\ln\frac{1-\e^{-at}}{\e^{bt}-1}.
\]
Take limits at the endpoints. For \(0<y<1\), in the radius problem
\eqref{eq:radius}, the two row divergences vary strictly in
opposite directions between their Bernoulli parameters.
Equating them gives the center parameter \(q=u(w/y)\).
Substitution of the uniform row gives
\begin{equation}\label{eq:fexplicit}
        f(y)\ln2=(1-y)\ln2+yL(w/y)-L(w).
\end{equation}
Write \(r=u(w)\), so \(q\le r\le1/2\).
Differentiation gives
\begin{align*}
 f'\ln2={}&-\ln2+L(w/y)+qw/y+(r-q)w',\\
 f''\ln2={}&q(1-q)(w'-w/y)^2/y\\
           &-r(1-r)(w')^2+(r-q)w'' .
\end{align*}
We have \(w(0)=0\) and
\begin{align*}
 w'&=b/(1-\e^{-bt})-a/(\e^{at}-1),\\
 0<w''&=\frac{b^2}{4\sinh^2(bt/2)}
       -\frac{a^2}{4\sinh^2(at/2)}<U(y),\\
 U(y)&=t^{-2}-\frac{a^2}{4\sinh^2(at/2)}.
\end{align*}
The first inequality uses the decrease of \(z/\sinh z\).
The function \(U\) increases to \(a^2/12\). Indeed
\(\sinh^3 z>z^3\cosh z\) for \(z>0\). For this last inequality,
differentiate the log ratio and multiply by
\(z\sinh z\cosh z\). The resulting expression vanishes at zero
and has derivative \(4\sinh z(z\cosh z-\sinh z)>0\).
At the endpoints of the intervals
\([0,.35],[.35,.6],[.6,1]\), respectively, \(w'\) at the left
exceeds \(1.34,1.68,2.04\), and \(U\) at the right is below
\(1.27,1.63,1.95\). Thus \(0<U<w'\).
Convexity gives
\[
 0\le w'-w/y\le yU(y)/2,\qquad
 r-q\le r(1-r)(1-y)w'.
\]
Dividing \(f''\ln2\) by \(r(1-r)\) bounds the result above by
\(yU^2/4-(w')^2+(1-y)w'U<0\). This proves strict concavity.

For clarity we give the remaining scalar checks with slack.
Use the knots
\[
              0,\ .1,\ .26,\ .43,\ .5,\ .55,\ .58 .
\]
On each interval take the tangent to \(f\) at its midpoint
(at zero for the first interval) and the chord of \(h\).
At both endpoints except zero the tangent minus the chord
plus \(10^{-4}y\) is below \(-2\cdot10^{-5}\).
At zero it is zero. This proves the claimed bound by concavity.
Using \eqref{eq:fexplicit} and \eqref{eq:bsc} gives
\begin{align*}
 f(.5879)-h(.5879)&<-10^{-6},\\
 f(.588)-h(.588)&>10^{-6},\\
 -.032<f'(.59)&<f'(.58)<-.022,\\
 -.055<h'(.59)&<h'(.58)<-.045 .
\end{align*}
Hence \(f-h\) is increasing on \([.58,.59]\).
For \([.59,1]\) reverse the chord and tangent roles. Use the knots
\[
 .59,\ .60,\ .62,\ .65,\ .69,\ .74,\ .80,\ .86,\ .91,\ .95,\ 1 .
\]
The chord of \(f\) minus the midpoint tangent to \(h\) exceeds
\(3\cdot10^{-5}\) at both ends of each interval, using the
tangent at 1 for the last interval and excluding equality at 1.
Thus \(f>h\) on \([.59,1)\).

All decimals in the inequalities are rational. For instance the
checks here and below can be made using
\(\ln x=2\sum_{k\ge0}z^{2k+1}/(2k+1)\),
\(z=(x-1)/(x+1)\), after scaling to \(1\le x\le2\) by powers
of two. With 32 terms the tail is at most
\(2|z|^{65}/(65(1-z^2))\). For \(\exp x\), halve the argument
until its absolute value is at most one, use degree 32 with
error at most \(3/33!\), and square back. The accompanying
verification file uses rational enclosures. It also yields
\(-.000198<e_1(1/69)<-.000197\) and
\(.000207<e_2(1/69)<.000208\) by refining the same bounds.
\end{IEEEproof}

This already proves \eqref{eq:smallpair} without an optimization
over a numerical grid. Take \(p=1/69\). Up to \(.58\) use the
lemma and the same-point bound. Beyond \(.58\), use
\(H_1\ge B_1(.58)\). For \(J(y)=A_1(y)+10^{-4}y\) and
\(z=.5854\), substitution gives
\[
  -4\cdot10^{-4}<J'(z)<0,\quad J(z)<B_1(.58)-5\cdot10^{-5}.
\]
The tangent at \(z\) is therefore below \(B_1(.58)\) throughout
\([.58,1]\). Together with \(M<-1/150\) and the strict slope
gap at zero, this proves the first inequality. For the second,
\(B_2'(.591)>.007\) and
\(f(.591)-h(.591)>.00007\). Thus \eqref{eq:running} gives
\(H_2(.591)=B_2(.591)\), as required.

\subsection{The switch position}
First consider any strictly concave smooth profile \(g=g_p\)
with \(0<p<1/2\), and let \(v=g'(c)\).
Extend \eqref{eq:reading} to real \(m>0\).
If \(mv\le\lambda\), then \(e_m<0\). Indeed
\(A_m\) decreases to the right of \(c\), and \(H_m(c)>B_m(c)\)
since \(B_m'(c)<0\). To the left of \(c\) use
Lemma~\ref{lem:cross}. Conversely \(mv\ge\mu\) implies \(e_m>0\).
At \(c\) there is contact with \(B_m\), and the right derivative
of \(A_m-H_m\) equals \(\mu-\lambda>0\).

Thus only \(v>0\) and \(\lambda<mv<\mu\) require analysis.
The unique maxima of \(A_m,B_m\) occur at \(x>c\) and \(z<c\),
respectively. Write
\begin{equation}\label{eq:maxdiff}
                d(m,p)=A_m(x)-B_m(z).
\end{equation}
For \(y\le z\) the same-point bound is strictly negative.
On \([z,1]\) the majorant equals \(B_m(z)\).
It follows that \(e_m\) has the sign of \(d\). Moreover
\[
      \partial_m d=g_p(x)-g_p(z)>0
\]
since \(g_p'(x)=-A'(x)/m>0\). At the two ends of the range
\(d\) is strictly negative and strictly positive, respectively.
There is exactly one switch at a real position \(\tau(p)\),
with \(\lambda<\tau(p)v<\mu\).

We next show how this switch moves with the crossover probability.
Use \(s=\ln((1-p)/p)>0\) as a parameter. For any \(0<y<1\)
put \(\beta=1-y\), and \(k(s)=u(s)(1-u(s))\). Then
\begin{align}
 (\ln2) g_p'(y)&=\ln 2-L(s)-s u(\beta s),\notag\\
 \frac{(\ln2)\,\partial_s g_p'(y)}{s k(\beta s)}
      &=\beta-\int_\beta^1 \frac{k(ts)}{k(\beta s)}\,\dd t .
                                                  \label{eq:logit}
\end{align}
The ratio under the integral decreases strictly in \(s\) for
\(t>\beta\), by \(k(s)=1/(4\cosh^2(s/2))\). The right side
increases from \(2\beta-1\) to \(\beta\).
As \(g_p'(y)\) starts at zero and tends to one, it has a
strictly positive \(s\)-derivative wherever \(g_p'(y)>0\).
For \(y=c>1/2\) it has a unique zero at a positive \(s\),
with positive derivative there. Denote the corresponding
crossover by \(p_*\), so \(g_p'(c)>0\) exactly for \(p<p_*\)
in \(0<p<1/2\). The bounds \(g_{.026}'(.588)>0\) and
\(g_{.027}'(.5879)<0\) give the stated bracket.

At the switch, \(g_p'\) is positive throughout \([z,x]\).
Consequently
\[
        \partial_s d=m\int_z^x\partial_s g_p'(y)\,\dd y>0 .
\]
All maximizers used here are interior with strictly negative
second derivatives, so the differentiations follow from the
implicit function theorem. The switch \(\tau(p)\) is strictly
increasing, with positive derivative, on \((0,p_*)\).
It tends to infinity at \(p_*\) and is less than one near zero
since \(v\to1\) and \(\mu<1\). This defines \(p_j\) uniquely by
\(\tau(p_j)=j\). The tests using \(mv\) apply also to \(p=0,1/2\),
proving \eqref{eq:delay}.

\subsection{Optimizing all positions by balancing two}
Fix \(0<p<p_*\) and let \(y_0>c\) maximize \(g_p\).
For \(y\ge y_0\) we have \(A_m'(y)\le-\lambda\) and \(H_m\)
is nondecreasing. Hence the quotient in \eqref{eq:reading} is
at most the larger of its value at \(y_0\) and \(-\lambda\).
But \(M\ge f'(0)-h'(0)>-.05>-\lambda\), by
\eqref{eq:fexplicit} and Lemma~\ref{lem:cross}. It therefore
suffices to use \(0<y\le y_0\). There the quotient equals
\[
 \min_{0\le t\le y}
      \frac{A(y)-B(t)+m(g_p(y)-g_p(t))}{y}.
\]
It is nondecreasing in \(m\) since \(g_p\) is increasing up
to \(y_0\). It is also nondecreasing as \(s\) increases.
Indeed \eqref{eq:logit} shows that a positive derivative
\(g_p'(t)\) stays positive and increases with \(s\). Integrate
on \([t,y]\) to compare the two increments. The allowed
interval \((0,y_0]\) can only expand. Thus \(e_m(p)\) is
nondecreasing in \(m\) and nonincreasing in \(p\) on this range.

Only \(p\in(p_j,p_{j+1})\) can give positive margin for the
specified pattern. On this interval the margin is exactly
\(\min\{-e_j(p),e_{j+1}(p)\}\). Both functions are continuous
by \eqref{eq:running} on compact subintervals of \(y>0\).
The omitted region near zero contributes at most \(M+o(1)\)
uniformly in \(p\), by the same-point bound.
Their order reverses at the endpoints. The two monotonicities
give the asserted balancing rule.

\subsection{The width and margin constants}
Let
\[
 \begin{split}
 w_0&=(\lambda+\mu)/2,\qquad Q=-g_{p_*}''(c),\\
 a_*&=-\left.\partial_p g_p'(c)\right|_{p=p_*},\\
 D_1&=w_0/a_*,\qquad D_2=(\mu^2-\lambda^2)/(4cQ).
 \end{split}
\]
All are strictly positive. Near \(p_*\) use \(v=g_p'(c)\)
as a smooth parameter and put \(w=mv\).
For \(w\in[\lambda,\mu]\), the maxima of \(A_m,B_m\) solve
\(vX'(y)+wg_p'(y)=0\), for \(X=A,B\), respectively.
At \(v=0\) the common solution \(c\) is simple.
Taylor expansion gives, uniformly in \(w\),
\begin{align}
 x&=c+\frac{v(w-\lambda)}{wQ}+O(v^2),\notag\\
 z&=c+\frac{v(w-\mu)}{wQ}+O(v^2),\notag\\
 \frac{d(m,p)}{v}
   &=\frac{(\mu-\lambda)(w-w_0)}{wQ}+O(v).\label{eq:switchscale}
\end{align}
Indeed subtract the common value at \(c\) from each maximum.
For \(A_m\) the gain is \(v(w-\lambda)^2/(2wQ)+O(v^2)\),
and for \(B_m\) replace \(\lambda\) by \(\mu\).
These expansions hold with derivatives in \(w\), by smoothness
after removing the common value. Thus the equation for a tie
is \(w=w_*(v)\) with \(w_*\) smooth, \(w_*(0)=w_0\).
Solving \(v=w_*(v)/j\) gives \(p_j\) as a smooth function of
\(1/j\), with first two terms \(p_*-D_1/j\).
This proves \eqref{eq:width} by the mean value theorem.

For large \(j\), \(p\in[p_j,p_{j+1}]\), and \(m=j,j+1\), we
have \(\lambda<mv<\mu\). Differentiate in \(w\)
in \eqref{eq:switchscale} and expand at the tie. Uniformly,
\begin{equation}\label{eq:dswitch}
 d(m,p)=\frac{(\mu-\lambda)w_0}{Q j^2}
                         (m-\tau(p))+O(j^{-3}).
\end{equation}
Here \(v=w_0/j+O(j^{-2})\), and \(z<c\) with \(c-z\)
of order \(1/j\). On \(y\le z\) the quotient in
\eqref{eq:reading} is at most \(-c_1/j\) for some \(c_1>0\),
by Lemma~\ref{lem:cross} and the strict derivative gap at \(c\).
On \(y\ge z\) its numerator is at most
\(d(m,p)-c_2 j(y-x)^2\), for a fixed \(c_2>0\), by uniform
strict concavity of \(g_p\) near \(p_*\) on all of \([0,1]\).
Testing \(x\) gives \(d(m,p)/x\). Thus a maximizing \(y\)
satisfies \(c_2jx(y-x)^2\le d(m,p)(x-y)\), so
\(|y-x|=O(j^{-3})\). Since \(M<0\) is fixed, the bounds
\(d(m,p)/x\le e_m(p)\le d(m,p)/y\) imply
\[
            e_m(p)=d(m,p)/c+O(j^{-3}).
\]
The smaller signed margin at \(j,j+1\) is maximized to leading
order by \(\tau=j+1/2\). No other positions reduce the margin,
by the preceding subsection. Equation \eqref{eq:dswitch}
therefore gives \eqref{eq:symopt} uniformly in \(N>j\), completing
Theorem~\ref{th:delay}.
\section{Sharp Margins for One Rise}\label{sec:rise}

We keep the pair \eqref{eq:pair} and now allow arbitrary
binary-input \(R\) and arbitrary finite auxiliaries. As before,
\(f=F_W,\ h=F_V\), and \(c\) is the crossing in
Lemma~\ref{lem:cross}. Put \(A=f+F_R,\ B=h+F_R\) and
\(q=2j+1\) for \(j\ge1\).

\subsection{What a receiver can do without communication}
For a finite channel \(X\), write
\[
 s_n(X)=\max_Q\min_i\sum_z\min\{(X^n)_i(z),Q(z)\},
\]
with one index \(i\) for each input word and a probability
law \(Q\) on the output words. Put \(Z_X=\max_y F_X(y)\)
for \(0\le y\le1\). This exponent
agrees with the limit of the positive-rate strong converse
formula of \cite{OCCB} as the rate decreases to zero.
Here we prove the statement for exactly one message and use
it to test the sign of a comparison
over \emph{all} tolerances.

\begin{proposition}\phantomsection\label{pr:free}
For the pair \eqref{eq:pair}, suppose \(\eta(R)>0\) and all
rows of \(T\) have a common output in their supports. Put
\(X=WRT^m,\ Y=VRT^m\). Then
\[
 \operatorname{sign} E(X,Y)=\operatorname{sign}(Z_X-Z_Y),
\]
where \(Z_X=\lim_{n\to\infty}-n^{-1}\log s_n(X)\).
For either assistance, \(\M^a(X^n,s_n(Y))\ge s_n(Y)/s_n(X)\).
\end{proposition}
\begin{IEEEproof}
The exponent assertion holds for every channel.
A single message suffices exactly when \(\K_{X^n}(u)\le1\).
The power overlap bound of Appendix~\ref{app:uniform}
gives \(-n^{-1}\log s_n(X)\ge Z_X\).
For \(r=Z_X+\delta+1/n\), with \(\delta\) from
Theorem~\ref{th:uniform}, we have \(U_X(r)\le-\delta\).
Hence \(\K_{X^n}(2^{-nr})\le1\), proving the limit with
an error at most \(\delta+1/n\). Dividing the caps of any
\(k\)-message protocol by \(k\) reduces overlap by at most
a factor of \(k\). This gives the last assertion.

If \(Z_X\ge Z_Y\), evaluate \eqref{eq:formula} at a maximizer
of \(F_X\). Since \(\HH F_Y\le Z_Y\), this gives \(E\ge0\),
strictly if \(Z_X>Z_Y\). Conversely, if \(E\ge0\), a witness
\(x\) exists since \(\Delta(0)\le M<0\). Necessarily \(x\ge c\).
A maximizer \(z\) of \(F_Y\) lies in \((0,1)\), since \(F_Y\)
vanishes at both ends. If \(z\le x\), then
\(\HH F_Y(x)=Z_Y\), giving \(Z_X\ge Z_Y\), strictly if \(E>0\).
If \(z>x\), Lemma~\ref{lem:cross} gives \(F_X(z)>F_Y(z)\).
This proves the sign identity.
\end{IEEEproof}

For a noiseless \(R\) and a constant \(T\), both exponents
are one, whereas \(E>0\). Indeed \(h(y)+y\) is nondecreasing
and concave, and \(f(y)+y\) increases to one by concavity
and \(f'(1)>-1\) from \eqref{eq:fexplicit}. Thus the sign test
can fail when the maximum moves to the right endpoint.

\subsection{Exact optimization over unrestricted auxiliaries}
\begin{theorem}[Two-point formula]\phantomsection\label{th:two}
For \(N>j\), \(\Gamma_R(-^j+^{N-j})\) is independent of \(N\).
Denoting it by \(\gamma_j(R)\), we have
\begin{equation}\label{eq:two}
\begin{split}
 \gamma_j(R)=\max_{0\le l\le c\le x\le1}
 \Big[\min\Big\{&-M,-\Delta(l),\Delta(x),\\
           &\frac{B(l)-A(x)}{qx}\Big\}\Big]_+ .
\end{split}
\end{equation}
For fixed \(R\) with \(\eta(R)>0\),
\begin{equation}\label{eq:largej}
           \lim_{j\to\infty}q\gamma_j(R)=\max_{0\le l\le c} B(l).
\end{equation}
\end{theorem}
\begin{IEEEproof}
Suppose a positive margin \(r\) is achieved. At \(j+1\)
a witness \(x\) must lie in \((c,1)\). At \(j\) the majorant
has no contact in \([c,1]\) since \(\Delta\ge0\) there.
Its value at \(x\) is thus determined by one contact \(l<c\)
to the left. Then \(-M,-\Delta(l),\Delta(x)\ge r\), with
the bound at \(l=0\) also following from \(\Delta(0)\le M\).
The affine function in \eqref{eq:line} has values at most
\(-xr\) and at least \(xr\) at \(j,j+1\), respectively.
Extrapolating to zero gives \(A(x)-B(l)\le-qxr\).

Conversely, take any \(l,x\) giving a positive minimum in
\eqref{eq:two}. Use the nodes \(0,l,x\), giving height zero to
the first two and height \(2(B(l)-A(x))/q\) to \(x\).
At \(x\) the quotient is precisely the smaller of \(\Delta(x)\)
and
\[
        (2m-q)(B(l)-A(x))/(qx).
\]
At \(l\) the quotient is at most \(\Delta(l)\). Thus the
specified margin holds throughout the finite pattern.
Apply Lemma~\ref{lem:realize} and Theorem~\ref{th:binary}
for the zero case. The maximum exists by compactness.

For \eqref{eq:largej}, note \(A(x)\ge(1-x)B(l)\).
Indeed by concavity \(f(x)\ge(1-x)f(c)/(1-c)\) and
\(f(c)=h(c)\ge (1-c)h(l)/(1-l)\).
Also \(F_R(x)\ge(1-x)F_R(l)/(1-l)\) by applying concavity
to a maximizing fixed prior in \eqref{eq:augprofile} at \(l\).
This gives the upper bound. For any fixed \(0<l<c<x<1\)
let \(j\to\infty\) in \eqref{eq:two} after multiplication
by \(q\), then take \(x\uparrow1\), where \(A(1)=0\).
Varying \(l\) proves equality.
\end{IEEEproof}

\subsection{The extremal effects of rare noise}
Knowing the overlap alone determines the order of a margin
but leaves room for different leading constants. Define
\[
 H_*=h(c)+c,\qquad d=h'(1)-f'(1).
\]
Write \(\phi(z)=1-\log(1+2^{-z})\).
Here \(0<H_*<1\) by strict increase of \(h(y)+y\), and
\(d>0\) by \eqref{eq:lowgap} and smoothness at 1.
For \(0<\eta<1\) and \(L=\log(1/\eta)\) define two positive numbers \(r_-,r_+\)
by
\begin{equation}\label{eq:extreme}
       q r_-+Lr_-/d=H_*,\qquad
       q r_++\phi(Lr_+/d)=H_* .
\end{equation}
Both are of order \(1/(q+L)\). The binary erasure channel
\(\mathrm{BEC}(\eta)\) erases with probability \(\eta\).

\begin{theorem}[Extremal constants]\phantomsection\label{th:extreme}
As \(\eta\downarrow0\), uniformly in the delay \(j\ge1\),
\begin{align}
 \inf_{\eta(R)=\eta}\gamma_j(R)&=r_-\big(1+O(1/L)\big),\notag\\
 \sup_{\eta(R)=\eta}\gamma_j(R)&=r_+\big(1+O(1/L)\big).
                                                     \label{eq:rare}
\end{align}
The same equivalents hold for \(\mathrm{BEC}(\eta)\) and
\(\BSC(\eta/2)\), respectively. For every fixed delay, the ratio
of the largest to the smallest margin therefore tends to
\[
              \frac{-\log(2^{1-H_*}-1)}{H_*}\simeq 2.97001 .
\]
\end{theorem}
\begin{IEEEproof}
Write \(\bar B(y)=h(y)+y\). We have \(B(l)\le H_*\) for \(l\le c\).
When \(x>c\) contributes positively in \eqref{eq:two},
\eqref{eq:side} implies
\[
   \bar B(x)-H_* < x-F_R(x)\le\log(1+2^{-L(1-x)}).
\]
For \(x\le(1+c)/2\) the bound \(C 2^{-L(1-c)/2}/q\)
on the margin is exponentially small in \(L\) even after
multiplication by \(L(q+L)\), uniformly in \(q\). Otherwise strict increase of \(\bar B\)
forces \(z=L(1-x)\) to be bounded by an absolute constant.
In this range
\begin{align}
 \Delta(x)&=d z/L+O((z/L)^2),\qquad f(x)=O(z/L),\notag\\
 \phi(z)-z/L&\le F_R(x)\le z.\label{eq:boundary}
\end{align}
For \(\BSC(\eta/2)\), \eqref{eq:bsc} gives
\(\phi(z)-z/L\le F_R(x)\le\phi(z)\).
For \(\mathrm{BEC}(\eta)\) one has
\[
       F_R(x)=\min\{z,1\}+O(1/L).
\]
Indeed for \(t=1-x\) use
\(-t\log(\eta+(1-\eta)2^{-x/t})\) and bound the sum by
one to two times its larger term.

Let \(\psi=\phi\) for the universal upper bound and
\(\psi(z)=z\) for the upper bound on the erasure example.
In the latter case a contributing \(z\) must be below 1 since
\(H_*<1\). Any positive candidate margin \(r\) in this range
satisfies \(Lr/d\le z+O(1/L)\), \(qr=O(1)\), and
\[
                qr+\psi(Lr/d)\le H_*+O(1/L).
\]
On the bounded interval in question both choices of \(\psi\)
have derivative bounded below by a positive constant. Thus \(r\)
is at most the corresponding root in \eqref{eq:extreme} plus
\(O(1/(L(q+L)))\).

For the universal lower bound take \(\psi(z)=z\), and for the
symmetric example take \(\psi=\phi\). Write \(r_0\) for the
corresponding root. Take \(l=c-K/L\) with a fixed sufficiently
large \(K\). The strict derivative gap at \(c\) gives
\(-\Delta(l)\ge r_0\), and by \eqref{eq:side},
\(B(l)\ge H_*-O(1/L)\). Put
\[
 z=(1-C_0/L)Lr_0/d,\qquad x=1-z/L.
\]
Since \(Lr_0/d\) stays bounded, \eqref{eq:boundary} gives
\(\Delta(x)\ge(1-2C_0/L)r_0\) for large \(C_0\).
Also \(A(x)\le\psi(z)+O(1/L)\). Reducing \(r_0\) to
\((1-C_0/L)r_0\) reduces the left side of its defining
equation by at least \(c_0 C_0/L\), since its derivative is
at least \(c_1(q+L)\). This absorbs the errors at \(l,x\).
Hence \(B(l)-A(x)\ge q(1-C_0/L)r_0\). Substitution in
\eqref{eq:two} proves the two lower bounds and the result.
\end{IEEEproof}

\section{A Finite Construction and a Sufficient Blocklength}\label{sec:finite}

The closure argument in Lemma~\ref{lem:realize} does not control
the size of its channels. Here we give explicit growth orders for
the resources required by Theorem~\ref{th:binary}. They depend
on the locations of the changes of sign. In particular one does
not have to place a separate peak for each position of a long run.

\begin{theorem}\phantomsection\label{th:finite}
There are absolute constants \(c,C>0\) with the following
property. For \eqref{eq:pair}, fix \(R\) and a length-\(N\)
pattern \(\sigma\) with \(P=P_R(\sigma)<\infty\). Write
\(K=1+L_R(\sigma)\). There is a single strictly positive rational
channel \(T\) with
\begin{align}
 \log\max\{|\cX_T|,|\cY_T|\}&\le C H,\notag\\
                       H&=K\sqrt P\log(2NP),\label{eq:size}
\end{align}
such that \(\sigma_m e_m(T)\ge c/P\) throughout the pattern.
It can be specified by at most \(1+|J(\sigma)|\) symmetric
branches and one uniform output replacement probability, with
\(O(KH)\) bits per branch and for the replacement probability.
For both choices of assistance on either side,
\begin{equation}\label{eq:effect}
 \sigma_m b_n^{a,b}(WRT^m,VRT^m)\ge cn/(2P)
\end{equation}
and, with \(X=WRT^m,\ Y=VRT^m\),
\[
      \sigma_m\log\frac{s_n(Y)}{s_n(X)}\ge cn/(2P)
\]
simultaneously for all \(m\le N\) and all
\begin{equation}\label{eq:length}
             n\ge C N K^2 P^3\log^2(2NP).
\end{equation}
\end{theorem}

Thus for a fixed noisy \(R\) the worst case permits log alphabet
sizes \(O_R(N\log(2N))\) and a sufficient blocklength
\(O_R(N^7\log^2(2N))\). These are existence bounds. They do not
specify the smallest blocklength or an efficient implementation
of the simulated channels.

\begin{IEEEproof}
We first choose one center \(x_i\) and one height \(p_i\) per
run. Write \(s=|J(\sigma)|\), so \(s+1\le C\sqrt P\).
Set \(\delta=c_1/P\) for a sufficiently small absolute \(c_1>0\).
We will use centers on the left for negative runs and on the
right for positive runs. At time \(m\), let
\[
 U_m=\max_i\{\max(A(x_i),B(x_i))+mp_i\}.
\]
We arrange that the current run is the unique maximizer with
a gap of at least \(4\delta\) to all other runs. The designated
side, A for plus and B for minus, also wins by \(4\delta\) at
its own center.

If there is a rise, take the construction following
\eqref{eq:intervalgap} with the following adjustment. Keep
\(k_1=2k_0,\ p_1=0\) and use
\[
 \begin{aligned}
 d_i&=\frac{k_0}{2(s+1)}+8\delta(j_i+1/2),\\
 k_{i+1}&=k_i-d_i,\qquad
 p_{i+1}=p_i+d_i/(j_i+1/2).
 \end{aligned}
\]
Since \(\sum_i d_i<k_0\) for small \(c_1\), all the prescribed
levels belong to \eqref{eq:window}. The slopes are bounded and
the lines have the required gap at integers. The two sides at a
center differ by \(x_i|\Delta(x_i)|\), which suffices by
\eqref{eq:intervalgap}. The numerator functions \(A,B\) have
Lipschitz constants \(O(K)\) by \eqref{eq:side}. Centers on
the same side are therefore separated by at least
\(c_2/(K\sqrt P)\), and opposite sides have a fixed separation.

For a pattern without rises, \(K=1\). Use the fixed centers
\(l=k_0/4\) for minus and \(x=1-1/512\) for plus. Even for a noiseless \(R\), the fixed-point estimates
\(A(x)>2k_0,\ B(l)\le k_0/2,\ \Delta(x)>1/32768\) and
\(\Delta(l)<-1/400\) follow from Lemma~\ref{lem:binarypair}
and the estimates at the left endpoints of \(I,J\) above.
In particular \(A(x)-B(l)>k_0\). For a constant pattern take only its own
center with height zero. If the switch follows position \(j\),
use heights zero at \(x\) and \((A(x)-B(l))/(j+1/2)\) at \(l\).
The same gaps follow, now with \(P=1+j\).
For these two fixed interior centers the estimate
\begin{equation}\label{eq:localLip}
             |Z(y)-Z(x_i)|\le C K|y-x_i|
                 \qquad(Z=A,B)
\end{equation}
holds uniformly in \(R\) and \(0\le y\le1\). Indeed each \(G_p\) in
\eqref{eq:augprofile} is concave and between 0 and 1.
Its secants to a fixed interior point are bounded using the
endpoint secants. Taking the maximum preserves
these bounds. In the case with a rise, \eqref{eq:localLip}
has already been established by the global Lipschitz bound.

In either construction we have \(0\le p_i\le C\),
\(x_i\ge c_3,\ 1-x_i\ge c_3/K\), and separation at least
\(c_2/(K\sqrt P)\). At every negative center \(x_i\) we have
\(\Delta(y)<-1/400\) throughout \([0,x_i]\).
Let \(G=\lceil C_0 H\rceil\) with \(C_0\) a sufficiently
large absolute constant. Take the disjoint union \(T^0\) of
the channels in Lemma~\ref{lem:peak} with centers \(x_i\) and
heights \(G+p_i\). Put \(g=F_{T^0}-G\). By \eqref{eq:sum},
\(g(x_i)\ge p_i\). For \(Z=A,B\) we also have
\begin{equation}\label{eq:perturb}
 \sup_{0\le y\le1}\{Z(y)+mg(y)\}
 \le\max_i\{Z(x_i)+mp_i\}+\delta .
\end{equation}
Indeed, at any \(y\) at most one center is within
\(c_2/(3K\sqrt P)\). By \eqref{eq:peak2}, the normalized profile of
each remaining branch is at most \(-C_4\log(2NP)\).
Increasing \(C_0\) makes \(C_4\) arbitrarily large.
If there is no nearby branch with normalized profile greater
than \(-4\), the log-sum bound in \eqref{eq:sum} gives
\(g(y)<-3\), which suffices since \(Z\le2\).
Otherwise, the other branches together increase the nearby
profile by at most \(C(s+1)2^{-C_4\log(2NP)}\) by the same
bound. We can make this and the exponentially small rounding
term contribute less than \(\delta/2\) even after multiplication
by \(m\le N\). The remaining excess over the corresponding
center, with \(v=|y-x_i|\), is bounded by
\[
       CKv-cm\min\{G^2v^2,Gv\}.
\]
For \(Gv\ge1\) this is nonpositive. Otherwise it is at most
\(C'K^2/(mG^2)\le\delta/2\). This proves \eqref{eq:perturb}.

The input and output alphabet sizes of \(T^0\) are equal to
some \(d_0\le 2^{C G}\). To make the channel strictly positive,
replace its output by an independent uniform symbol with probability
\(\theta=2^{-\lceil C_5 G K\rceil}\).
All profiles decrease weakly by data processing. At each chosen
center the loss can be kept below \(\delta/N\). Indeed put
\(\alpha=1-x_i\ge c_3/K\). The value \(2^{-F_X(x_i)}\) is
the minimum over input laws of the \(\ell_{1/\alpha}\) norm of
the vector with coordinates \(\sum_j p_j X_j(z)^\alpha\).
Test a minimizing law for \(T^0\) in the perturbed problem.
Subadditivity of the power \(\alpha\) and the triangle inequality
give
\[
 2^{-F_T(x_i)}\le
       (1-\theta)^\alpha 2^{-F_{T^0}(x_i)}+\theta^\alpha .
\]
The loss is at most \(\log(1+d_0\theta^\alpha)\), exponentially
small in \(G\) for sufficiently large \(C_5\).
The bounds on the description length follow from
Lemma~\ref{lem:peak} and this choice of \(\theta\).

Write \(\tilde g=F_T-G\) for the final profile. At a plus time
the entire B curve \(B+m\tilde g\) is at most \(U_m-3\delta\)
by \eqref{eq:perturb}, while the winning A datum is at least
\(U_m-\delta\). At a minus time the entire A curve is at most
\(U_m-3\delta\), and the B datum at the winning left center is
at least \(U_m-\delta\). The nondecreasing majorant preserves
this lower bound to the right. To the left use the same-point
bound by \(\Delta\), including the initial interval specified
above. Together with \(M<-1/150\), \eqref{eq:reading} proves
the margin. Equations \eqref{eq:joint} and \eqref{eq:size}
give \eqref{eq:effect} for \eqref{eq:length}. The same winning
data show \(\sigma_m(Z_X-Z_Y)\ge2\delta\), as the common
shift \(mG\) cancels. Applying the estimate in the proof of
Proposition~\ref{pr:free} to \(\nu=n(m+2)\) factors gives the
last assertion, with the same orders of constants.
\end{IEEEproof}
\section{Discussion}\label{sec:end}

In a comparison at fixed error the common channel contributes
the same additive term to both targets. Requiring one budget
inequality to hold across tolerances introduces the one-message
constraint. For the binary pair its effect can be detected
without communication, and delayed reversals distinguish a
binary symmetric auxiliary from an unrestricted one.

Three quantitative questions remain. The optimal order of the
finite-blocklength error for the signed difference may be
smaller than for the individual costs. The alphabet bounds
in Theorem~\ref{th:finite} provide no matching lower bounds.
Finally, \eqref{eq:quad} decides attainment of a single upper
extremum. Which other boundary points of the joint region in
Theorem~\ref{th:compact} are attained by finite channels?

\appendices
\section{Uniform Finite-Blocklength Bounds}\label{app:uniform}

For Theorem~\ref{th:uniform} it suffices, by grouping, to use
\(b_i=1+C_\infty(X_i)\) and \(\rho=(\sum_i b_i^2)^{1/2}\).
All constants below are absolute. Near order one we mix in
the Shannon center to control fluctuations. Near order zero
we need only a one-sided estimate.

\subsection{Variational identities and the central region}
For a single channel \(X\) let \(\pi=pK\) be a joint law on
allowed input-output pairs, with output marginal \(q\). Write
\[
 D_\pi=D(K\Vert X\mid p),\quad
 J_\pi=\E_\pi\log\frac{X_i(z)}{q(z)}=I_\pi-D_\pi ,
\]
where \(I_\pi\) is mutual information. The functions \(D_\pi\)
and \(-J_\pi\) are convex and continuous on the allowed face
of the probability simplex. This follows from concavity of
conditional entropy and entropy. We use
\begin{align}
 t C_{1-t}(X)&=\max_p\min_{K}(D_\pi+tJ_\pi),
                     &&0<t<1,\label{eq:varlow}\\
 s C_{1+s}(X)&=\max_\pi(sJ_\pi-D_\pi),
                     &&s>0.\label{eq:variational}
\end{align}
Substitute \(I_\pi=\min_Q\sum_i p_iD(K_i\Vert Q)\),
exchange minima and normalize \(X_i^{1-t}Q^t\) rowwise to get
\[
 \min_K(D_\pi+tJ_\pi)=
                  \min_Q t\sum_i p_iD_{1-t}(X_i\Vert Q).
\]
Convexity in \(Q\) and minimax \cite{Sion} give \eqref{eq:varlow}.
For finite payoffs first mix a fraction \(\epsilon\) of the
uniform law into \(Q\), at cost at most \(-\log(1-\epsilon)\),
then let \(\epsilon\downarrow0\).

For \eqref{eq:variational} replace the input marginal in the
denominator of \(D_\pi=D(\pi\Vert pX)\) by a variable \(p'\)
and maximize the objective also over \(p'\). Equality requires
\(p'=p\). Optimizing the posterior inputs at fixed \(p',q\) gives
\[
       (1+s)H(q)+\sum_z q(z)\log\sum_i p'_i X_i(z)^{1+s}.
\]
Optimization over \(q,p'\) gives \eqref{eq:sibson}.
In particular any maximizing \(\pi=pK\) satisfies
\begin{equation}\label{eq:gibbs}
 \log\frac{K_i(z)}{X_i(z)}
 =s\left(\log\frac{X_i(z)}{q(z)}-C_{1+s}(X)\right)
           \quad \pi\text{-almost surely}.
\end{equation}
This follows by equality in the two optimizations, since the
output law is proportional to
\((\sum_i p_i X_i^{1+s})^{1/(1+s)}\).

We give a uniform modulus at order one. Put \(b=1+C_\infty(X)\).
Under \(pX\) define
\(Z_0=\log(X_i(z)/(pX)_Z(z))\) and let \(\mu=\E Z_0\).
Its upper tail above \(v\ge0\) is at most \(2^{b-1-v}\).
Indeed the set of outputs where any row exceeds \(2^v\)
times the output law has probability at most
\(2^{-v}\sum_z\max_i X_i(z)\). Its lower tail below \(-v\) is at most
\(2^{-v}\), by comparison with \(p\otimes(pX)_Z\).
Hence for \(|t|\le c/b\),
\begin{equation}\label{eq:mgf}
 \log \E_{pX}2^{t(Z_0-\mu)}\le C b^2 t^2 .
\end{equation}
For example, integrating
\(\Pr(|Z_0|>b+v)\le2^{-v}\) bounds the \(k\)-th absolute
centered moment by \(k!(C_0 b)^k\). Sum the exponential series
starting at \(k=2\).

Since
\(
 J_\pi=\E_\pi Z_0-D(q\Vert(pX)_Z)
\)
and this last divergence is at most \(D_\pi\), the entropy
variational inequality and \eqref{eq:mgf} give
\begin{align*}
 tJ_\pi-D_\pi
 &\le \log \E_{pX}2^{tZ_0}\le t\mu+Cb^2t^2,\\
 D_\pi+tJ_\pi
 &\ge -(1-t)\log \E_{pX}2^{-tZ_0/(1-t)}\\
 &\ge t\mu-C'b^2t^2
\end{align*}
for \(0<t\le c'/b\). For the lower bound in \eqref{eq:varlow},
fix an input attaining the Shannon capacity \(C_1(X)\), so
\(\mu=C_1(X)\), and minimize over \(K\). The first line
applies to every input
in \eqref{eq:variational}. Thus
\[
       C_{1+t}(X)-C_{1-t}(X)\le C'' b^2 t .
\]
The resulting bound \(C_1(X)-C_{1-t}(X)\le C b^2 t\)
extends to \(0\le t\le1\) by \(C_1(X)\le b\).
Averaging over uses and testing \(t=c'/\rho\) in
\eqref{eq:lowercurve} and \eqref{eq:uppercurve} proves
\eqref{eq:modulus}. By convexity and monotonicity of \(U\)
and concavity and monotonicity of \(L\), displacement by
\(1/\nu\) costs at most this much anywhere on either curve.

\subsection{Two one-sided inequalities}
For an arbitrary budget \(2^{\nu R}Q\), the overlap in a row is
bounded above by its power overlap with exponent \(1-t\),
\(0<t<1\). Taking the worst row and using the product radius gives
\[
          u\le 2^{\nu t(R-C_{1-t})}
\]
for any budget meeting the constraints in \eqref{eq:K}. Thus
\(R\ge U(r)\), including \(t=1\) by continuity.
Conversely the product of radius centers at order \(1+\lambda\)
satisfies for every row \(P\) of the product
\[
 \sum_z(P(z)-2^{\nu R}Q(z))_+
        \le 2^{-\nu\lambda(R-C_{1+\lambda})}.
\]
This is Markov's inequality under \(P\) applied to
\((P/Q)^\lambda\). It gives \(R\le L(s)\) for the optimal rate.
At \(u=1\) the cost is exactly \(2^{\nu C_\infty}\).

\subsection{The small-error side}
Write \(R=\nu^{-1}\log\K_Z(u)\) and
\(h=C_0\rho/\nu\), with a sufficiently large absolute \(C_0\).
For \(1/2\le u<1\), \(s\ge1/\nu\). Suppose
\(R+3h<L(s-1/\nu)\le C_\infty\). Minimize the average of
\(D_{\pi_i}\) subject to the average of \(J_{\pi_i}\) being at
least \(R+2h\), one joint law per use. The largest possible average
is \(C_\infty\), by \eqref{eq:variational} as the multiplier tends
to infinity. Strict feasibility in the relative interior follows
by mixing with a small amount of a law positive on every allowed
pair. Convex duality gives a multiplier \(\lambda\ge0\) and
optimal laws with averages \(D_*,J_*\) such that
\begin{equation}\label{eq:dualslack}
 D_*+\lambda h
  =\lambda(R+3h-C_{1+\lambda})\le s-1/\nu .
\end{equation}
For \(\lambda>0\) this follows by complementary slackness and
\eqref{eq:variational}. If \(\lambda=0\), then \(D_*=0\).
At every position \eqref{eq:gibbs} holds, including the latter
case with a zero right side.

Draw independent pairs from these optimal laws, let \(q_i\) be
their output marginals, and put
\[
      S=\sum_i\log(X_i(Z_i|I_i)/q_i(Z_i)).
\]
Here \(X_i\) denotes the channel at position \(i\), and \(I_i,Z_i\)
are the sampled symbols. Under any joint law with output \(q_i\),
the upper tail of a summand above \(v\) is at most
\(2^{b_i-1-v}\), by the row-maximum argument above. By \eqref{eq:gibbs}, on the set where the
log ratio is below \(-v\), the conditional sampling law is
pointwise at most \(2^{-(1+\lambda)v}q_i\). This bounds the
lower tail by \(2^{-(1+\lambda)v}\), including \(\lambda=0\). Thus \(\Var S\le C\rho^2\).

For any candidate output law \(Q\), with probability at least
\(13/16\) both \(|S-\nu J_*|\le\nu h\) and
\(Q(Z^\nu)/\prod_i q_i(Z_i)\le8\), by Chebyshev's and Markov's
inequalities. There \(2^{\nu R}Q\) is at most
\(8\cdot2^{-\nu h}\le1/8\) times the true row mass. Also by
\eqref{eq:gibbs} the log likelihood ratio of the sampling law to
the true channel with the same input distribution is at most
\(\nu(D_*+\lambda h)\). Hence the error averaged over these
inputs is at least
\[
      \frac{13}{16}\frac78\,2^{-\nu(D_*+\lambda h)}
                          > 2^{-\nu s}
\]
by \eqref{eq:dualslack}, a contradiction. This proves
\(R\ge L(s-1/\nu)-3h\) and hence \eqref{eq:high}.

\subsection{A common output law for arbitrary products}
To prove \eqref{eq:low}, smooth each candidate center at
position \(i\) by mixing in a fraction \(1/(2\nu)\) of the
normalized row maximum of \(X_i\). This raises divergences by at most \(-\log(1-1/(2\nu))\le1/\nu\)
and caps the log likelihood ratio of every row at
\(b_*=\max_i b_i+\log\nu\le C\rho\).

Choose a partition of \([0,1]\) into at most
\(1+\lceil\nu C_1\rceil\) intervals on each of which the
average capacity \(C_{1-t}\) drops by at most \(1/\nu\).
At each partition point take smoothed radius centers of order
\(1-t\) for all positions. Denote the initial centers by \(q_i^0\).
Follow a continuous path \((t,(\hat q_i)_i)\) by increasing
\(t\) with the centers fixed at their left endpoint values,
then interpolating linearly to the next centers at fixed \(t\).
Include these joining segments also at \(t=1\).
For any choice of one row \(P_i\) at each position,
\begin{equation}\label{eq:nearcenter}
 \sum_i D_{1-t}(P_i\Vert\hat q_i)\le\nu C_{1-t}+2 .
\end{equation}
Indeed each divergence is bounded by the capacity at the old
endpoint plus \(1/\nu\), by monotonicity in order and
quasiconvexity in the reference law. Each is at most \(b_i\).

At each point on this path form the mixture
\begin{equation}\label{eq:mixture}
 \omega=(1+t\rho)^{-2},\qquad q_i=(1-\omega)\hat q_i+\omega q_i^0 .
\end{equation}
There is a probability law \(Q_*\), independent of all input
choices, such that throughout the path
\begin{equation}\label{eq:universal}
                \prod_i q_i\le2^{C\rho} Q_* .
\end{equation}
For each interval use its two endpoint centers and the initial
center. Average their mixed product uniformly over the
interpolation parameter and independently over a mixing weight
in \([0,1]\). Each monomial in the expansion is a nonnegative
multiple of two factors of the form \(x^k(1-x)^{l-k}\),
\(l\le\nu\). Its maximum in one parameter is at most \(\nu+1\)
times its integral, by the binomial formula and the beta integral.
Also average over intervals. The resulting factor is at most
\((1+\lceil\nu C_1\rceil)(\nu+1)^2\), whose logarithm is
\(O(\rho)\). This covers points with either parameter fixed
at an endpoint as well.

Fix the input word. On the support of row \(P_i\) write
\[
 \begin{split}
 J_i&=\log(P_i/q_i),\\
 a_i&=-\log\sum_{z:P_i(z)>0}P_i(z)^{1-t}q_i(z)^t,\\
 U_i&=2^{a_i}P_i^{1-t}q_i^t .
 \end{split}
\]
Set \(U_i=0\) off this support, including at \(t=1\). We have
\(J_i\le b_*,\ 0\le a_i\le t b_i\). Under the product of the
\(U_i\) put
\[
 S=\sum_i J_i,\quad \mu=\E S,\quad \sigma^2=\Var S,\quad A=\sum_i a_i.
\]
All quantities are continuous along the path for this input
word. By summing against \(q_i\) and \(P_i\), respectively, for
\(v\ge0\) we have
\begin{align}
 \Pr(J_i<-v)&\le2^{a_i-(1-t)v},\notag\\
 \Pr(J_i>v)&\le2^{a_i-tv}.\label{eq:tails}
\end{align}

\subsection{A variance term from the Shannon center}
\begin{lemma}\phantomsection\label{lem:variance}
For every \(0\le t\le1\), \(A\le\nu F(t)+C\).
When \(0\le t\le1/2\), we also have
\begin{equation}\label{eq:priced}
 A\le\nu F(t)+C(1+t\rho)
                     -c\frac{t^2\sigma^2}{(1+t\rho)^2}.
\end{equation}
\end{lemma}
\begin{IEEEproof}
Let \(\hat a_i,a_i^0\) be defined as \(a_i\) with the two
respective centers in \eqref{eq:mixture}. Convexity gives
\(a_i\le(1-\omega)\hat a_i+\omega a_i^0\).
Since \(a_i^0\le t(C_1(X_i)+1/\nu)\), the modulus at order
one and \eqref{eq:nearcenter} give
\[
      A\le\nu F(t)+2t+C\omega t^2\rho^2 .
\]
This proves the first assertion.

Suppose \(0<t\le1/2\). We show that with \(v_i=\Var_{U_i}J_i\),
\begin{align}
 a_i^0 &\le t(C_{1-t}(X_i)+1/\nu)-c t^2 v_i\notag\\
 &\quad{}+C t^2\big(b_i^2+\log^2(1/\omega)\big).
                                                 \label{eq:charge}
\end{align}
If \(tb_i\ge c_0\) for a small fixed \(c_0>0\), then
\(v_i\le Cb_i^2\) by \eqref{eq:tails} and \(a_i\le tb_i\),
so the bound follows from the same modulus.

For \(tb_i<c_0\) write \(Z_i=\log(P_i/q_i^0)\) and set
\(V_i=\E_{P_i}\min\{(Z_i)_+^2,t^{-2}\}\).
The bound
\[
       2^{-x}\ge1-(\ln2)x+c\min\{x_+^2,1\}
\]
follows from Taylor's formula on \([0,1]\) and convexity.
Apply it to \(tZ_i\) under \(P_i\).
Since \(\E_{P_i}Z_i\le b_i\) and \(t^2 V_i\le1\), taking
negative logarithms gives
\[
 a_i^0\le t\E_{P_i}Z_i+C t^2 b_i^2-c' t^2 V_i .
\]
Indeed \(1-(\ln2)t\E_{P_i}Z_i\) is bounded away from zero,
and adding \(c t^2 V_i\) increases its logarithm by at least
a constant times that quantity.

To compare the two moments, the negative part of \(J_i\)
has bounded second moment under \(U_i\) by \eqref{eq:tails}.
For its positive part use \(U_i/P_i=2^{a_i-tJ_i}\),
\(J_i\le Z_i+\log(1/\omega)\), and
\[
       x^2 2^{-tx}\le C\min\{x^2,t^{-2}\}\quad (x\ge0).
\]
In particular
\[
 \min\{(J_i)_+^2,t^{-2}\}
 \le2\min\{(Z_i)_+^2,t^{-2}\}+2\log^2(1/\omega).
\]
It follows that \(v_i\le C(1+V_i+\log^2(1/\omega))\).
Use \(\E_{P_i}Z_i\le C_1(X_i)+1/\nu\) to obtain
\eqref{eq:charge}. Multiply by \(\omega\), sum, and combine
with \eqref{eq:nearcenter}. Since \(\nu\le\rho^2\),
\(\omega t^2\rho^2\le1\) and
\(\log^2(1+t\rho)\le C(1+t\rho)\), this proves
\eqref{eq:priced}. At \(t=0\) it holds directly.
\end{IEEEproof}

\subsection{Two concentration estimates}
\begin{lemma}\phantomsection\label{lem:central}
For \(0\le t\le1/2\) and \(H\ge C_0\rho\), with \(C_0\)
large enough, we have
\begin{align}
 \Pr(S\le\mu+H/2)&\ge1/2,\label{eq:median}\\
 \Pr(-H/2-1/t\le S-\mu\le H/2)&\ge\frac{c}{1+t\sigma}.
                                               \label{eq:smallball}
\end{align}
Use \(1/0=\infty\).
\end{lemma}
\begin{IEEEproof}
If \(\sigma\le H/4\), use Chebyshev's inequality. Otherwise
\(J_i\le b_*\) and \(\Pr(J_i<-v)\le2^{b_*-v/2}\) imply
\[
       \sum_i\E |J_i-\E J_i|^3\le C b_*(\sigma^2+1).
\]
Indeed \(|\E J_i|\le C b_*\). Up to a sufficiently large
multiple of \(b_*\), bound the third power of the centered
variable by that cutoff times its square. Beyond the cutoff,
tail integration contributes at most \(C2^{-2b_*}\) per use.
The Berry--Esseen inequality for independent summands
\cite{Berry} bounds the distribution function error for
\((S-\mu)/\sigma\) by \(C\sum_i\E|J_i-\E J_i|^3/\sigma^3\le C' b_*/\sigma\).
The standard normal
mass on \([0,H/(2\sigma)]\) is at least \(cH/\sigma\),
since \(H/\sigma<4\). Thus \eqref{eq:median} holds for
sufficiently large \(C_0\). The normal mass on the standardized
interval in \eqref{eq:smallball} is bounded below by a constant
times \(\min\{1,(H+1/t)/\sigma\}\). The two distribution
function errors can be absorbed in half of this bound by
\(b_*\le C\rho\). This proves \eqref{eq:smallball}.
\end{IEEEproof}

For \(t\) near one, \(J_i\) can have a very heavy negative
tail. We use different scales for its two deviations.
\begin{lemma}\phantomsection\label{lem:tilted}
For \(1/2\le t\le1\), with probability at least \(2^{-C\rho}\),
\begin{equation}\label{eq:typical}
 S\ge\mu-C\rho,\qquad (1-t)(S-\mu)\le C\rho .
\end{equation}
\end{lemma}
\begin{IEEEproof}
Put \(D_i=-(1-t)J_i\). We have \(D_i\ge-b_*\) and
\(\Pr(D_i>v)\le2^{a_i-v}\) by \eqref{eq:tails}.
Condition each position on \(D_i\le4b_*\).
The joint event has probability at least
\(1-\nu 2^{-3b_*}\ge1/2\). Use subscript \(c\) for the
resulting product law. Conditioning increases \(\E S\) weakly
and reduces \(\sum_i\E D_i\) by at most
\(\nu(5b_*+2)2^{-3b_*}\le C\), by tail integration.
Let \(Z=\sum_i(D_i-\E_c D_i)\) and \(v=\E_c Z^2\).
By both bounds in \eqref{eq:tails}, the second moments of
\(D_i\) are at most \(C(1+a_i)^2\), so \(v\le C\rho^2\).

If \(v\ge\rho^2/(4\nu)\), independence and the bound \(5b_*\)
on each centered summand give
\[
        \E_c Z^4\le25b_*^2v+3v^2\le C\rho^2 v .
\]
By H\"older's inequality,
\(\E_c(-Z)_+=\E_c|Z|/2\ge c v/\rho\).
The contribution from \(Z<-D\rho\) is at most \(v/(D\rho)\).
Taking a large absolute \(D\), the event
\(-D\rho\le Z\le0\) has probability at least \(c'v/\rho^2\),
which suffices since \(\log\nu\le C\rho\). This event gives
both bounds in \eqref{eq:typical}.

For \(v<\rho^2/(4\nu)\), choose \(j\) with largest
\(\E_c(b_*-J_j)\). The event \(J_j\ge-1\) has probability
at least \(2^{-b_*-1}\) under the conditioned law. Indeed it
has probability at least \(1/2\) under \(P_j\), on it
\(U_j/P_j=2^{a_j-tJ_j}\ge2^{-b_*}\), and it implies the
conditioning event at that position. For the other positions,
Markov's inequality gives probability at least \(1/\nu\) for
\[
       \sum_{i\ne j}(b_*-J_i)
                      \le\sum_i\E_c(b_*-J_i).
\]
If the right hand side vanishes this holds surely.
By Chebyshev's inequality, with probability at least
\(1-1/(4\nu)\),
\[
          \sum_{i\ne j}(D_i-\E_c D_i)\ge-\rho.
\]
Intersect these two events and use independence of position
\(j\). We obtain \(S\ge\E_c S-b_*-1\) and
\(Z\ge-\rho-5b_*\). This proves \eqref{eq:typical} under
the original law with probability at least \(2^{-C\rho}\).
The small-variance case includes \(t=1\), where all \(D_i=0\).
\end{IEEEproof}

\subsection{Completing the small-overlap bound}
Fix \(0<u\le1/2\) and \(r=-\nu^{-1}\log u\).
For \(\nu r\le D_0\), a large absolute constant, take \(t=0\).
Then \(U_i=P_i,\ \mu\le\nu C_1+1\). By \eqref{eq:median},
\(2^{\nu C_1+1+C\rho}\prod_i q_i^0\) covers half of every row.
By \eqref{eq:modulus}, \(C_1-U(r)\le C_{D_0}\rho/\nu\).

Suppose \(\nu r>D_0\) and put
\[
       R_0=U(r-D_0/\nu),\qquad H=C_*\rho .
\]
For each input word traverse the entire path, including its
joining segments, until \(\mu=\nu R_0+H\).
If the mean starts lower, take \(t=0\). If it remains larger,
take the final endpoint at \(t=1\). This choice may depend on
the input word. At the chosen point
\[
          \nu F(t)\le\nu r-D_0+t\nu R_0.
\]
On the tilted support the true product row and the caps
\(2^{\nu R_0+2H}\prod_i q_i\), divided by \(\prod_i U_i\),
have respective negative logarithms
\begin{equation}\label{eq:twoloss}
              A-tS,\qquad A+(1-t)S-\nu R_0-2H .
\end{equation}

For \(t\le1/2\) use the event in \eqref{eq:smallball}.
By \eqref{eq:priced}, both losses in \eqref{eq:twoloss}
are at most
\begin{equation*}
 \nu r-D_0+1+C(1+t\rho)-tH/2
                         -c\left(\frac{t\sigma}{1+t\rho}\right)^2 .
\end{equation*}
For the second loss the term \(-tH/2\) may in fact be replaced
by \(-(1+3t)H/2\). The start case uses only the upper bound
on the mean. For any \(\epsilon>0\),
\[
 \log(1+t\sigma)\le
     \log(1+t\rho)+C_\epsilon+
                  \epsilon\left(\frac{t\sigma}{1+t\rho}\right)^2 .
\]
Thus, taking \(D_0,C_*\) sufficiently large and
\(\epsilon<c\), the two losses are at most \(\nu r+\log P\),
where \(P\) is the probability of the event.

For \(t>1/2\) use Lemma~\ref{lem:tilted} and
\(A\le\nu F(t)+C\). The two losses are at most
\[
 \nu r-D_0+C+C'\rho-tH,\qquad
 \nu r-D_0+C+C'\rho-(1+t)H.
\]
The second inequality remains valid at the final endpoint
because the term involving \(S\) vanishes. Again both losses
are at most \(\nu r+\log P\) for large enough \(C_*\).

In either case summing the smaller mass over the event gives
overlap at least \(2^{-\nu r}\). Replace the chosen product by
the common output law in \eqref{eq:universal}, increasing the
log budget by at most \(C\rho\). The resulting caps work for
every input word. Finally \(R_0-U(r)\le C_{D_0}\rho/\nu\)
by \eqref{eq:modulus}. This proves \eqref{eq:low} and
completes the proof of Theorem~\ref{th:uniform}.
\section*{Acknowledgment}
OpenAI Codex was used extensively in all sections and the
appendix. It generated manuscript text and contributed to the
problem formulation, derivations and proofs, including the uniform
bounds, the constructions and the binary examples. It also assisted
with literature searches, preparation of the figure, development of
the supplementary verification code and checks of the arguments.
The author assumes responsibility for all content and errors.

\linespread{0.94}\selectfont


\begin{thebibliography}{99}
\raggedright
\urlstyle{same}
\bibitem{Bennett}
C. H. Bennett, P. W. Shor, J. A. Smolin, and A. V. Thapliyal,
``Entanglement-assisted capacity of a quantum channel and the
reverse Shannon theorem,'' \emph{IEEE Trans. Inf. Theory}, vol.~48,
no.~10, pp.~2637--2655, Oct. 2002, \doi{10.1109/TIT.2002.802612}.

\bibitem{Cao}
M. X. Cao, N. Ramakrishnan, M. Berta, and M. Tomamichel,
``Channel simulation: Finite blocklengths and broadcast channels,''
\emph{IEEE Trans. Inf. Theory}, vol.~70, no.~10, pp.~6780--6808,
Oct. 2024, \doi{10.1109/TIT.2024.3445998}.

\bibitem{CLMW}
T. S. Cubitt, D. Leung, W. Matthews, and A. Winter,
``Zero-error channel capacity and simulation assisted by non-local
correlations,'' \emph{IEEE Trans. Inf. Theory}, vol.~57, no.~8,
pp.~5509--5523, Aug. 2011, \doi{10.1109/TIT.2011.2159047}.

\bibitem{DC}
B. Doolittle and E. Chitambar,
``Certifying the classical simulation cost of a quantum channel,''
\emph{Phys. Rev. Res.}, vol.~3, no.~4, Art. no.~043073, 2021,
\doi{10.1103/PhysRevResearch.3.043073}.

\bibitem{OFB}
A. Oufkir, O. Fawzi, and M. Berta,
``Optimality of meta-converse for channel simulation,''
\emph{IEEE Trans. Inf. Theory}, vol.~72, no.~7, pp.~4522--4536,
Jul. 2026, \doi{10.1109/TIT.2026.3689356}.

\bibitem{OCCB}
A. Oufkir, M. X. Cao, H.-C. Cheng, and M. Berta,
``Exponents for shared randomness-assisted channel simulation,''
\emph{IEEE Trans. Inf. Theory}, vol.~72, no.~5, pp.~2624--2640,
May 2026, \doi{10.1109/TIT.2026.3665384}.

\bibitem{LiLY}
S.-B. Li, K. Li, and L. Yu,
``Large deviation analysis for the reverse Shannon theorem,''
\emph{IEEE Trans. Inf. Theory}, vol.~72, no.~8, pp.~5335--5355,
Aug. 2026, \doi{10.1109/TIT.2026.3696715}.

\bibitem{LWK}
V. Lungu, A. B. Wagner, and I. Kontoyiannis,
``Fine asymptotics for approximate simulation of symmetric channels,''
2026, \arxiv{2610.15877}.

\bibitem{Rag}
M. Raginsky, ``Shannon meets Blackwell and Le Cam: Channels,
codes, and statistical experiments,'' in \emph{Proc. IEEE Int.
Symp. Inf. Theory}, 2011, pp.~1220--1224,
\doi{10.1109/ISIT.2011.6033729}.

\bibitem{MPST}
X. Mu, L. Pomatto, P. Strack, and O. Tamuz,
``From Blackwell dominance in large samples to R\'enyi divergences
and back again,'' \emph{Econometrica}, vol.~89, no.~1,
pp.~475--506, 2021, \doi{10.3982/ECTA17548}.

\bibitem{OYB}
A. Oufkir, Y. Yao, and M. Berta, ``Strong converse exponent of
channel interconversion,'' \emph{Ann. Henri Poincar\'e},
online first, 2026, \doi{10.1007/s00023-026-01758-0}.

\bibitem{OB}
A. Oufkir and M. Berta, ``Channel dichotomies,'' 2026,
\arxiv{2610.41858}.

\bibitem{SHT}
T. Shariat, M. Hoogsteder-Riera, and M. Tomamichel,
``Monotonicity of the R\'enyi channel capacity under non-signaling
assisted channel simulation,'' 2026, \arxiv{2609.34213}.

\bibitem{BRS}
S. Bandyopadhyay, V. Roychowdhury, and U. Sen,
``Classification of nonasymptotic bipartite pure-state entanglement
transformations,'' \emph{Phys. Rev. A}, vol.~65, no.~5,
Art. no.~052315, 2002, \doi{10.1103/PhysRevA.65.052315}.

\bibitem{DFLY}
R. Duan, Y. Feng, X. Li, and M. Ying, ``Trade-off between
multiple-copy transformation and entanglement catalysis,''
\emph{Phys. Rev. A}, vol.~71, no.~6, Art. no.~062306, 2005,
\doi{10.1103/PhysRevA.71.062306}.

\bibitem{Sibson}
R. Sibson, ``Information radius,'' \emph{Z. Wahrscheinlichkeitstheorie
Verw. Gebiete}, vol.~14, no.~2, pp.~149--160, 1969,
\doi{10.1007/BF00537520}.

\bibitem{Nak}
B. Nakibo\u{g}lu, ``The R\'enyi capacity and center,''
\emph{IEEE Trans. Inf. Theory}, vol.~65, no.~2, pp.~841--860,
Feb. 2019, \doi{10.1109/TIT.2018.2861002}.

\bibitem{AC}
B. Nakibo\u{g}lu, ``The Augustin capacity and center,''
\emph{Probl. Inf. Transm.}, vol.~55, no.~4, pp.~299--342,
2019, \doi{10.1134/S003294601904001X}.

\bibitem{Aug}
B. Nakibo\u{g}lu, ``The sphere packing bound via Augustin's method,''
\emph{IEEE Trans. Inf. Theory}, vol.~65, no.~2, pp.~816--840,
Feb. 2019, \doi{10.1109/TIT.2018.2882547}.

\bibitem{Wilkie}
A. J. Wilkie, ``Model completeness results for expansions of the
ordered field of real numbers by restricted Pfaffian functions
and the exponential function,'' \emph{J. Amer. Math. Soc.}, vol.~9,
no.~4, pp.~1051--1094, 1996, \doi{10.1090/S0894-0347-96-00216-0}.

\bibitem{Dries}
L. van den Dries, \emph{Tame Topology and O-Minimal Structures}.
Cambridge, U.K.: Cambridge Univ. Press, 1998,
\doi{10.1017/CBO9780511525919}.

\bibitem{Sion}
M. Sion, ``On general minimax theorems,'' \emph{Pacific J. Math.},
vol.~8, no.~1, pp.~171--176, 1958, \doi{10.2140/pjm.1958.8.171}.

\bibitem{Berry}
L. H. Y. Chen, L. Goldstein, and Q.-M. Shao,
\emph{Normal Approximation by Stein's Method}.
Berlin, Germany: Springer, 2011, ch.~3,
\doi{10.1007/978-3-642-15007-4}.
\end{thebibliography}
\end{document}